\documentclass[11pt,reqno]{amsart}
\usepackage{amssymb,microtype}
\usepackage[hidelinks,bookmarksnumbered,pdfdisplaydoctitle]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Mazur's finite-generation conjecture in the cyclotomic tower},
  pdfauthor={Liam Price},
  pdfsubject={Abelian varieties, first derivatives of Iwasawa classes and cyclotomic heights}}
\calclayout
\allowdisplaybreaks[2]
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Qb}{\overline{\Q}}
\newcommand{\Qp}{\Q_p}
\newcommand{\Zp}{\Z_p}
\newcommand{\Cp}{\C_p}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Aff}{\mathbb A}
\newcommand{\OO}{\mathcal O}
\newcommand{\R}{\mathcal R}
\newcommand{\Eb}{\mathcal E^\dagger}
\newcommand{\PP}{\mathcal P}
\newcommand{\LL}{\mathcal L}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\rig}{\mathrm{rig}}
\newcommand{\dif}{\mathrm{dif}}
\newcommand{\dR}{\mathrm{dR}}
\newcommand{\cris}{\mathrm{cris}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\BK}{\mathrm{BK}}
\newcommand{\BdR}{B_{\dR}}
\newcommand{\Be}{B_e}
\newcommand{\Ds}{D_{\dR}}
\newcommand{\loc}{\operatorname{loc}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\vphi}{\varphi}
\newcommand{\vp}{\varepsilon}
\newcommand{\tors}{\mathrm{tors}}
\newcommand{\pair}[2]{\langle #1,#2\rangle}
\newcommand{\jet}{\partial_e}
\newcommand{\xto}[1]{\xrightarrow{#1}}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Fil}{Fil}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\MT}{MT}
\DeclareMathOperator{\trdeg}{trdeg}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Span}{span}
\newcommand{\ie}{\mathrm i}
\newcommand{\klog}{\mathcal K}
\newcommand{\fr}{\mathrm{fr}}
\newcommand{\scal}{\mathrm{sc}}
\begin{document}

\title[Mazur's finite-generation conjecture]{Mazur's finite-generation conjecture\\
in the cyclotomic tower}
\author{Liam Price}
\date{27 December 2026}
\begin{abstract}
We prove Mazur's finite-generation conjecture using the arithmetic tensor
estimates of Fan and Wan and the connected Mumford--Tate theorem of
OpenAI. In fact, the points of an abelian variety over the field obtained
by adjoining all $p$-power roots of unity occur in one finite layer.
The key comparison takes place within a single layer. For a $g$-dimensional
abelian variety over $\Q$, simultaneous first-order lifting bounds the
transcendence degree of certain cyclotomic heights over the point logarithms
by $g^2$. A new character of sufficiently large conductor would supply
$g^2+1$ independent heights. We derive the independence statement by
using the same abelian variety on both division grids, with a uniform
estimate for translated torsion at places of bad reduction.
\end{abstract}
\maketitle

\section{The theorem and the two bounds}\label{sec:main}

Let $K$ be a number field, let $A/K$ be an abelian variety, and fix a
rational prime $p$. Write $K_\infty=K(\mu_{p^\infty})$ and let
$K_{\cyc}\subset K_\infty$ be the cyclotomic $\Zp$-extension of $K$.
Mazur's conjecture, in the formulation of \cite[Conjecture 3.0.1]{Stein},
concerns finite generation as an abelian group.

\begin{main}\label{thm:main}
For some integer $m_0$ one has
\[
             A(K_\infty)=A(K(\mu_{p^{m_0}})).
\]
In particular $A(K_{\cyc})$ is finitely generated.
\end{main}

\subsection*{Inputs and scope}
The proof uses two recent preprint results. We use the tensor exclusion
and the estimates leading to it in \cite[Propositions 3.7 and 16.3]{FW},
and connected Mumford--Tate equality in \cite[Theorem 1.1]{MT}.
The conclusion depends on the validity of those results. We specify the
tensor criterion in Section~\ref{sec:criterion} and check its application
in Sections~\ref{sec:avoid}--\ref{sec:cone}. In particular, the ordinary
hypothesis in \cite[Proposition 18.1]{FW} prevents direct application
of that proposition. The mixed logarithm assertion needed here is
proved below. We use standard local comparison and duality theorems in
the forms stated in the text. There is no hypothesis on the reduction
of $A$, on its Tate--Shafarevich group, or on a Selmer rank.

As $K$ varies, the two assertions of Theorem~\ref{thm:main} are
equivalent. Take $K'=K(\mu_p)$ for odd $p$ and $K'=K(\mu_4)$ for $p=2$.
Then $K_\infty$ is the cyclotomic $\Zp$-extension of $K'$, and a
finite set of generators is defined in a single finite layer.

\subsection*{Plan of the proof}
One linear map gives the upper bound. For the lower bound we
represent a matrix of heights by one point on a larger abelian
variety. Character idempotents separate the entries that must be
independent.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup

\subsection*{One layer at a time}
Write $G_F$ for the absolute Galois group of a field $F$.
Fix $\Qb\hookrightarrow\Cp$ and set
\[
 L_m=\Q(\mu_{p^m}),\qquad k_m=\Qp(\mu_{p^m}),\qquad
 L_\infty=\bigcup_m L_m,\qquad G_m=\Gal(L_m/\Q).
\]
There is just one place of $L_m$ above $p$. Its decomposition group
is $G_m$. Via the cyclotomic character $\kappa$ we have
\[
 \Gamma=\Gal(L_\infty/\Q)=\Zp^\times=\Delta\times\Gamma_0,
 \qquad
 \Gamma_0=\begin{cases}1+p\Zp & p>2,\\1+4\Z_2 &p=2,\end{cases}
\]
where $\Delta$ is the torsion subgroup. A character of level $m$ has
exact conductor $p^m$. We call its restriction to $\Delta$ its component.

Let $B/\Q$ be an abelian variety of dimension $g>0$ with a polarization
$\lambda$ over $\Q$. Use the unnormalized cyclotomic height
$h_m$ on $B(L_m)\times B^\vee(L_m)$ constructed in
Section~\ref{sec:split}. The field $\klog_m\subset\Cp$ is generated over
$\Qb$ by the coordinates of the local logarithms of all points in
$B(L_m)$ and $B^\vee(L_m)$, in algebraic tangent bases. It contains
the logarithms of all conjugates. The isogeny $\lambda$ makes the
second list redundant. Put $M_m=B(L_m)\otimes_{\Z}\Q$ and
$M_{m,\eta}=(M_m\otimes_\Q\Qb)_\eta$. We extend heights bilinearly
using our fixed embedding.

\begin{proposition}[Upper bound]\label{prop:upper}
Fix a component and a finite list of finite characters $\xi_i$ of
$\Gamma$ trivial on $\Delta$. For every character $\chi$ on that
component of sufficiently high level $m$, put $\eta_i=\chi\xi_i$.
For any $x_i\in M_{m,\eta_i}$ and $y_i\in M_{m,\eta_i^{-1}}$,
\[
 \trdeg_{\klog_m}\klog_m\bigl(h_m(x_i,\lambda y_i)\mid i\bigr)
 \ \leq\ g^2.
\]
The threshold is independent of the points.
\end{proposition}

\begin{proposition}[Lower bound]\label{prop:lower}
Let $F_0/\Q$ be finite Galois, with all geometric endomorphisms
of $B$ defined over $F_0$. Write $H_m$ for the image of $G_{F_0}$ in $G_m$.
Suppose $M_{m,\eta_i}\ne0$ and the unordered pairs
$\{\eta_i|_{H_m},\eta_i^{-1}|_{H_m}\}$ are disjoint for distinct $i$.
There are $x_i\in M_{m,\eta_i}$ and $y_i\in M_{m,\eta_i^{-1}}$
such that the $h_m(x_i,\lambda y_i)$ are algebraically independent
over $\klog_m$.
\end{proposition}

\subsection*{Why a common bound matters}
In dimension one, take the trivial twist and one twist trivial on
$\Delta$ but nontrivial on the image of $G_{F_0}$ in $\Gamma$.
At high levels the two unordered pairs of restrictions are disjoint.
In \eqref{eq:matrix} the same scalar multiplies both traced logarithm
products, which lie in $\klog_m$. If both heights are nonzero, their
ratio belongs to $\klog_m$. A zero height already precludes independence.
In higher dimension we count the entries of a single matrix instead.

\subsection*{Torsion in the tower}
We give the argument for the special case of Ribet's theorem
\cite{Ri} needed here.

\begin{lemma}\label{lem:torsion}
The group $B(L_\infty)_{\tors}$ is finite.
\end{lemma}

\begin{proof}
After a fixed finite extension of $\Qp$, $B$ has semistable reduction.
Its inertia group acts unipotently on every prime-to-$p$ Tate module
by the semistable reduction criterion. Its image in $\Gamma$ is
open since the local cyclotomic extension is totally ramified.
Choose an open pro-$p$ subgroup $\Gamma'$ of this image. For
$\ell\ne p$, on $B(L_\infty)[\ell^j]$ every element of $\Gamma'$
has $p$-power order, and also $\ell$-power order because it lifts to
a unipotent inertia operator on $T_\ell B$. Thus all prime-to-$p$
torsion is defined over the single number field fixed by $\Gamma'$.
It is finite by Mordell--Weil.

If the $p$-primary torsion were infinite it would contain points
of arbitrarily large order. The finite sets of their successive
$p$-multiples form a finitely branching tree, hence have an infinite
compatible branch. It gives a nonzero vector of $V_p B$ fixed by
$G_{L_\infty}$. The invariant space is stable under $G_\Q$, acting
through the abelian group $\Gamma$. Over a finite coefficient
extension it therefore contains a common eigenline with character
$\rho$. At $p$ this line is de Rham, being a subrepresentation of
a de Rham representation. A Hodge--Tate character factoring through
$\Zp^\times$ is a finite character times an integral power of $\kappa$.
Indeed on a sufficiently small open subgroup its logarithm is a
constant times $\log_p\kappa$ by continuity and additivity. That
constant is the eigenvalue of the normalized infinitesimal
cyclotomic action, an integer by the Hodge--Tate comparison
(Sen's theorem \cite{Sen}). The decomposition group at $p$ maps onto $\Gamma$,
so $\rho=\epsilon\kappa^j$ globally with $\epsilon$ finite and
$j\in\Z$. At any good prime $q\ne p$ the eigenvalue of arithmetic
Frobenius then has complex absolute value $q^j$, whereas the Weil
bounds for $B$ give $q^{1/2}$. This contradiction proves finiteness.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} from the two bounds]
The image $H$ of $G_{F_0}$ in $\Gamma$ is open. Choose $q=g^2+1$
finite characters $\xi_i$ trivial on $\Delta$ with pairwise distinct
restrictions to $H$. This is possible because the projection of $H$
onto $\Gamma_0$ is open. For all sufficiently high $\chi$ the
characters $\chi\xi_i$ have the same conductor as $\chi$. Their
restrictions to $H$ remain distinct even up to inversion. An equality
with an inverse would force $\chi^2|_H$ to lie in the fixed finite
list $(\xi_i\xi_j)^{-1}|_H$, whereas its order tends to infinity.
This also applies at $2$.

If $M_{m,\chi}\ne0$, then $M_{m,\chi\xi_i}\ne0$ for every $i$.
Indeed the characters on $\Delta$ have values in $\Qp$, and the
primitive characters of a given finite quotient of $\Gamma_0$ are
conjugate over $\Qp$. The representation $M_m$ is rational.
Propositions~\ref{prop:upper} and~\ref{prop:lower} now give incompatible
bounds for the same $q$ heights. Thus no character of sufficiently high
level occurs. There are only finitely many components. Since
$M_m^{\Gal(L_m/L_{m-1})}=M_{m-1}$ by averaging, the rational spaces
stabilize, say at $m_1$.

Let $b$ be the exponent of the finite group $B(L_\infty)_{\tors}$
of Lemma~\ref{lem:torsion}. For $P\in B(L_\infty)$ and
$\sigma\in\Gal(L_\infty/L_{m_1})$, the difference $\sigma P-P$
is torsion. Consequently
\[
              bB(L_\infty)\ \subseteq\ B(L_{m_1}).
\]
The right side is finitely generated by Mordell--Weil. The kernel of
multiplication by $b$ is finite, so $B(L_\infty)$ is finitely generated.

Finally take $B=\Res_{K/\Q} A$, omitting the trivial case $\dim A=0$.
Multiplication $K\otimes_\Q L_m\to KL_m$ selects one field factor.
Projection to it gives compatible surjections
\[
       B(L_m)=A(K\otimes_\Q L_m)\longrightarrow A(KL_m).
\]
A point lifts by taking zero in the other factors. Passing to the
union shows that $A(K_\infty)$ is finitely generated. A finite set of
generators is defined in one finite layer. The subgroup $A(K_{\cyc})$
is therefore finitely generated as well.
\end{proof}

\section{Lifting several incidences at once}\label{sec:lift}

Fix a topological generator $\gamma$ of $\Gamma_0$. On one component
of character space take $T=[\gamma]-1$. For a finite extension $E_0/\Qp$
let $\R_{E_0}(T)$ be the ring of Laurent series convergent on some
annulus $\rho_0<|T|<1$. Let $L=\Eb_{E_0}(T)$ be the subring of series
with bounded coefficients. It is a field. In fact, scale a nonzero
series to have largest coefficient norm one and let $j$ be the least
index attaining this norm. Such an index exists by convergence of the
negative tail and discreteness of the valuation. At radii sufficiently
near one, the term of index $j$ strictly dominates all the others.
For the lower indices first bound the tail at one inner radius and
then compare the finitely many remaining terms. The geometric series
for the reciprocal converges on this outer annulus and has bounded
Gauss norms there. In particular a fixed finite set of elements of
$L$ can be evaluated at every sufficiently high character.

For a coefficient field $E$ containing the values in question write
$E_s=E[s]/(s^2)$. The parameter $s$ means that $a\in\Gamma$ has
character value $\chi(a)(1+s\log_p a)$. Set
\[
 \delta=\log_p(\kappa(\gamma))(1+T)\frac{d}{dT}.
\]
This derivation preserves $L$, including its negative powers.
Write $f(\chi,s)=f(\chi)+s(\delta f)(\chi)$ for its first-order value, where
$T(\chi)=\chi(\gamma)-1$.

\begin{lemma}\label{lem:lift}
Fix $0<r<d$ and finitely many matrices $X_i\in\Mat_{d\times h_i}(L)$.
For every sufficiently high $\chi$, let $C\subset E^d$ be any $r$-plane
and let $a_i\in E^{h_i}$ satisfy $X_i(\chi)a_i\in C$.
There exist a free direct summand $C_s\subset E_s^d$ reducing to $C$
and lifts $a_{i,s}$ of the $a_i$ such that
\[
     \bigl(X_i(\chi)+s(\delta X_i)(\chi)\bigr)a_{i,s}\in C_s
               \qquad\text{for every }i .
\]
One threshold works for all the choices, including finite extensions
$E/E_0$ containing the character values.
\end{lemma}

\begin{proof}
Use a matrix $Y$ whose columns span the plane, normalized by making a
fixed $r$-row minor the identity matrix. In this chart the incidences
have equations $X_i a_i=Yb_i$. The corrections must solve
\begin{equation}\label{eq:linear}
 X_i\dot a_i+(\delta X_i)a_i =Y\dot b_i+\dot Y b_i,
 \qquad \dot Y_{\rm pivot}=0 .
\end{equation}
There is one unknown $\dot Y$ for the entire list. Over an algebraic
closure of $L$, extend $\delta$ by separability. At every solution of
the incidence equations differentiation gives a solution of
\eqref{eq:linear}.

Failure of solvability is a finite union of polynomial conditions.
For each rank $u$ of the coefficient matrix, set its $(u+1)$-minors
equal to zero, require one nonzero $u$-minor and require a nonzero
augmented $(u+1)$-minor. Use the empty minor at $u=0$. Encode each
inequality $f\ne0$ by $zf-1=0$ in an extra variable. Together with
the incidence and pivot equations each resulting system has no
geometric point over $L$. The Nullstellensatz expresses $1$ as a
polynomial combination of its equations over $L$.

There are finitely many systems and charts. The coefficients of all
these identities can be evaluated on one outer annulus. Thus no
specialized incidence can fail the rank test there. Linear elimination
gives corrections over $E$ itself. The columns of $Y+s\dot Y$ split
off by the same pivot block and give $C_s$.
\end{proof}

\begin{remark}
There is no evaluation homomorphism from the whole field $L$ at
a given character. Only the finitely many coefficients of the
identities are evaluated. In particular the proof does not differentiate
the coordinates of a specialized plane over a $p$-adic field.
\end{remark}

\begin{lemma}[Graph of the derivative]\label{lem:graph}
Let $d=2g$, $r=g$, and let $J_s:E_s^{2g}\to D_{0,E}\otimes_E E_s$
be a linear map, where $D_{0,E}=F_E\oplus U_E$ and both summands
have dimension $g$. Suppose $J_0$ has image $F_E$, kernel $C$,
and that its derivative induces an isomorphism $C\to D_{0,E}/F_E$.
For the lifts in Lemma~\ref{lem:lift} there is a single map
$A_\chi:U_E\to F_E$ such that every coefficient of $s$ in
$J_sX_i(\chi,s)a_{i,s}$ belongs to the graph of $A_\chi$.
\end{lemma}

\begin{proof}
Send $v\in C$ to the coefficient of $s$ in $J_sv_s$ for any lift
$v_s\in C_s$. Two lifts differ by an element of $sC_s$, annihilated by
$J_s$, so the map is well defined and linear. Its projection on $U_E$
is the given isomorphism. Its image is the desired graph.
\end{proof}

\section{The local comparison map}\label{sec:local}

Use $V=V_pB$ in the covariant convention. For its de Rham realization
put
\[
  D_0=\Ds(V),\qquad F=\Fil^0 D_0,\qquad D_0/F=\Lie B_{\Qp}.
\]
The polarization gives a perfect alternating pairing, with $F$
Lagrangian. We identify $\Ds(\Qp(1))$ with $\Qp$ using the
normalization of the Kummer logarithm on units. We first construct the
local map to which Lemma~\ref{lem:graph} will apply.

\subsection*{Two variables and two lattices}
Write $\R=\R_{\Qp}(\pi)$ for the Robba ring in the period variable and
$\Eb=\Eb_{\Qp}(\pi)$. Here $t=\log(1+\pi)$,
$\vphi(1+\pi)=(1+\pi)^p$ and $a(1+\pi)=(1+\pi)^a$ for
$a\in\Zp^\times$. The operator $\psi$ sends
$\sum_{b=0}^{p-1}(1+\pi)^b\vphi(y_b)$ to $y_0$.
Rings on the character variable $T$ will carry the argument $\Gamma$.
Let
\[
 D=D_{\rig}^\dagger(V),\qquad N=N_{\rig}(D),\qquad
 P(M)=M^{\psi=0},\qquad J:P(D)\longrightarrow P(N).
\]
Here $N$ is Berger's differential equation. We use the description
in \cite{Ber} and \cite[Theorem 3.5]{Na}. The two modules have rank
$2g$ and
\begin{equation}\label{eq:lattices}
 tN\subset D\subset N,\qquad D[1/t]=N[1/t],\qquad
 D^+_{\dif,m}(N)=k_m[[t]]\otimes_{\Qp}D_0
\end{equation}
for large $m$. Indeed their associated $B$-pairs have the same
$\Be$-part $\Be\otimes V$, with $\Be=B_{\cris}^{\vphi=1}$.
The lattices over $\BdR^+$ are $\BdR^+\otimes V$ and
$\BdR^+\otimes D_0$. The two filtration jumps of $V$ at $-1,0$
give the inclusions in \eqref{eq:lattices}.

Choose compatible primitive $p^m$-th roots $\zeta_m$. Under
$\iota_m=\vphi^{-m}$ one has $1+\pi\mapsto\zeta_m\exp(t/p^m)$.
For each fixed $y\in N$ and all sufficiently large $m$ put
$c_m(y)=(\iota_my)|_{t=0}\in k_m\otimes D_0$. These evaluations are
$\Gamma$-equivariant, and
\begin{equation}\label{eq:trace}
 c_m(\vphi y)=c_{m-1}(y),\qquad
 c_{m-1}(\psi y)=p^{-1}\Tr_{k_m/k_{m-1}}c_m(y).
\end{equation}
For the second equality expand $y$ in the $p$ summands defining
$\psi$. Only the zeroth survives the trace.

\subsection*{A bounded basis on the source}
For $M=D,N$, $P(M)$ is finite projective of rank $2g$ on each
component of an outer annulus by \cite[Theorem 3.1.1]{KPX}.
The following stronger assertion on the source is important for
Lemma~\ref{lem:lift}.

\begin{lemma}\label{lem:bounded}
Let $D^\dagger(V)$ be the overconvergent \'etale module.
On each component $P_b=(D^\dagger(V))^{\psi=0}$ is free of rank
$2g$ over $\Eb(\Gamma)$ and its scalar extension to $\R(\Gamma)$
is $P(D)$.
\end{lemma}

\begin{proof}
Choose an integral basis $e_j$ from a stable lattice of $V$, using
overconvergence \cite{CC}. For $a$ sufficiently large the coefficients
of $(\gamma_a-1)e_j$ for $\gamma_a=1+p^a$ reduce modulo $p$ into
$\pi^2\F_p[[\pi]]$, by continuity for the weak topology. For
$\rho<1$ sufficiently close to one their Gauss norms are at most
$\rho^2$. This follows by controlling the negative tail at a smaller
radius. Also $\|\gamma_a(\pi)-\pi\|_\rho\leq\rho^3$, increasing $a$
if needed. Expanding $(\gamma_a(\pi)/\pi)^j$ for every integer $j$
shows that $\|\gamma_a-1\|_\rho\leq\rho^2$ on the module in the
chosen basis.

On the summand $(1+\pi)\vphi^a D^\dagger(V)$ the action of
$\gamma_a$ transported to $D^\dagger(V)$ is $(1+\pi)\gamma_a$.
Thus the parameter for $1+p^a\Zp$ acts by
$S=(1+\pi)\gamma_a-1$, with $\|S-\pi\|_\rho\leq\rho^2$.
The operator $S$ is invertible on the Gauss completion by a Neumann
series. Telescoping the powers of $S$ and multiplication by $\pi$,
also for their inverses, gives
\[
        \|S^j e_i-\pi^j e_i\|_\rho\leq\rho^{j+1}
                    \qquad(j\in\Z).
\]
The change of Laurent basis is within $\rho$ of the identity and
is an isometry. Its inverse converges uniformly on each closed
subannulus. Equality of the norms as $\rho\to1$ shows that it
preserves the bounded subspaces in both directions.

Finally the iterated $\psi$-decomposition is
\begin{equation}\label{eq:cosets}
 P(M)=\bigoplus_{b\in(\Z/p^a\Z)^\times}
                         (1+\pi)^b\vphi^a M .
\end{equation}
The same formula holds before scalar extension for $D^\dagger(V)$.
The summands are permuted transitively, with stabilizer $1+p^a\Zp$
at $b=1$. Induction gives a basis over the full group ring, then
over each component. The finite coset decomposition of the coefficient
rings follows from the power map $1+T\mapsto(1+T)^{p^j}$ on outer
annuli. Averaging over the finite kernel and dividing by the coset
monomials preserves boundedness, since $j$ is fixed.
\end{proof}

\section{Specialization, derivatives and finite twists}\label{sec:spec}

Use a finite extension $E/\Qp$ containing the required character values
and roots of unity. It is a separate coefficient factor. Set
\[
 e_\chi=|G_m|^{-1}\sum_{u\in G_m}\chi(u)^{-1}\sigma_u,\qquad
 b_\chi=e_\chi\zeta_m\in k_m\otimes_{\Qp}E .
\]
The line $(k_m\otimes E)_\chi$ has basis $b_\chi$ by the primitive
Gauss sum formula. Division by $b_\chi$ below means taking a coordinate
on this line.

\begin{lemma}\label{lem:germs}
At every sufficiently high $\chi$ the maps $1-\vphi$ identify the
completed germs of degree-one analytic Iwasawa cohomology of $D,N$
with those of $P(D),P(N)$, compatibly with $J$. Specialization to
$E_s$ computes the inverse character deformation. For $D$, ordinary
local Iwasawa classes give generators of the germ. In the normalization
below, if $u$ is the Fontaine representative of such a class, its
Galois specialization over $E_s$ corresponds to the first-order value
of $(1-\vphi)u$ in $P(D)$.
\end{lemma}

\begin{proof}
For $M=D,N$ and their Tate duals the analytic Iwasawa complex is
$[M\xto{\psi-1}M]$ in degrees one and two. Its $H^1$ modulo torsion
is free of rank $2g$ over the ring of functions on the open weight
disk on each component. Its $H^1_{\tors}$ and $H^2$ are finite
dimensional over $\Qp$ \cite[Theorems 3.2--3.3]{Na}. These last
modules have zero germs away from finitely many characters. The
universal deformation comparison \cite[Theorem 4.4.8 and
Corollary 4.4.11]{KPX} and base change of the Herr complex identify
the surviving free germ after reduction modulo $s$ or $s^2$ with
cohomology of the corresponding inverse twist. On restriction to
$G_{k_m}$ the twisting factor is $1-s\log_p\kappa$ for characters
of conductor $p^m$.

Take finitely many representatives of bases of the free quotients for
$M$ and $M^\vee(1)$. Apply $1-\vphi$ to both sets. The residue pairing
on the two $\psi=0$ modules gives on these elements the Iwasawa
pairing, which specializes at opposite characters to local Tate
duality, up to invertible normalizations
\cite[Corollary 4.2.6, Definition 4.2.8 and Proposition 4.2.9]{KPX}.
Thus their pairing matrix is nonsingular. Both target fibers have
dimension $2g$, so the sections form bases there and on the completed
germs. This argument only uses the comparison at the characters in
question.

For $D$, generation by ordinary classes follows from
\cite[Corollary 4.4.11]{KPX}. The comparison on representatives
must also identify the linear term. For example, $\log_p(1+T)$
vanishes at every finite character but its derivative under $\delta$
is the nonzero constant $\log_p\kappa(\gamma)$. We therefore compare
the two maps over $E_s$ itself.

\smallskip
\noindent\emph{Normalization in the Herr complex.}
Set $a=1$ for odd $p$ and $a=2$ for $p=2$, and use the generator
$\gamma$ of $\Gamma_0$ from Section~\ref{sec:lift}. For $m\ge a$ put
\[
 \gamma_m=\gamma^{p^{m-a}},\qquad
 c=p^{-a}\log_p\kappa(\gamma)=p^{-m}\log_p\kappa(\gamma_m).
\]
Write $\eta_s(u')=\eta(u')(1+s\log_p u')$ for a finite character
$\eta$ deformed over $E_s$. Let $W=E_s(\eta_s^{-1})$ with basis $w=1$.
Here $\vphi$ and $\psi$ act on the period factor alone, and $\Gamma$
acts diagonally on a tensor product with $W$.

For $M=D$ or $N$ and $u\in M^{\psi=1}$, normalize the analytic
specialization by the following class in the $\psi,\gamma$ complex
of $M\otimes W$, with the $\gamma$-coordinate first.
\[
           \left[c\sum_{\delta\in\Delta}\delta(u\otimes w),\,0\right].
\]
Indeed in the inverse universal deformation the same formula with
$w$ replaced by the tautological basis is a cocycle. The coinvariant
identification in the proof of \cite[Theorem 4.4.8]{KPX} sends its
first coordinate to $c|\Delta|u$, a fixed nonzero multiple of $u$.
This fixes the scalar for both modules, independently of $\eta_s$.
We use invariants under the full finite factor $\Delta$ over $\Qp$.
Restriction to $k_m$ multiplies the first coordinate by
$\sum_{i=0}^{p^{m-a}-1}\gamma^i$, by the cocycle rule. Thus the
restricted class is
\begin{equation}\label{eq:dualrestriction}
 \left[c\sum_{g\in G_m}\widetilde g(u\otimes w),\,0\right],
\end{equation}
where the lifts run through coset representatives in $\Gamma$.
Changing a lift adds a $(\gamma_m-1)$-multiple of a $\psi$-fixed
element, hence a coboundary.

\smallskip
\noindent\emph{Comparison with ordinary specialization.}
Take a stable lattice $T_V$ in $V$. Write $\mathbf D(T_V)$ for
its integral \'etale module. Fontaine's isomorphism identifies an
integral local Iwasawa class $z=(z_n)_n$ with
$u\in\mathbf D(T_V)^{\psi=1}$. Write $z_n=\mathfrak h_n(u)$
for the local cohomology projection
\cite[Proposition I.8, Lemma I.9 and Theorem II.8]{BerE}.
It is functorial on lattices, commutes with
corestriction down the tower, and uses the same projection at $k_n$
if the tower is started there. After inverting $p$, $u$ belongs to
$D^\dagger(V)$ by \cite{CC,BerU}. Over $k_m$ the $\psi$-Herr
representative of $\mathfrak h_m(u)$ is $[cu,0]$.
Indeed the $\vphi$-Herr representative in \cite[Proposition I.8]{BerE}
has first coordinate $cu$ and second coordinate in $\ker\psi$,
which maps to zero in the $\psi$ complex. See also
\cite[Remark 3.4 and proof of Theorem 3.10]{Na}.

Let $W^+=\OO_E[s]/(s^2)\,w$ with the indicated action and put
$T'=T_V\otimes_{\Zp} W^+$. Since $W^+$ is trivial on $\ker\kappa$,
$\mathbf D(T')=\mathbf D(T_V)\otimes_{\Zp}W^+$ with diagonal
$\Gamma$-action. By $\operatorname{sp}^{\rm Gal}_{\eta_s}$ we
mean Shapiro's identification with cohomology for the inverse
tautological action followed by the coefficient map
$[b]\mapsto\eta_s(b)$ on $\Zp[[\Gamma]]$. We claim that
\begin{equation}\label{eq:ordinaryjet}
    \operatorname{sp}^{\rm Gal}_{\eta_s}(z)=
    \operatorname{cor}_{k_m/\Qp}\mathfrak h_m(u\otimes w)
       \quad\text{in }H^1(\Qp,T').
\end{equation}
Fix $r\ge1$ and choose $n\ge m$ such that $G_{k_n}$ acts trivially on
$W^+/p^r$. This choice uses the full character $\eta_s$, including
its logarithmic term. Modulo $p^r$, evaluation of the inverse
tautological module factors through the group ring of $G_n$.
By Shapiro, the left side reduces to
$\operatorname{cor}_{k_n/\Qp}((z_n\bmod p^r)\otimes w)$.
Indeed the map from the induced module sends the identity coset
to the map $t\mapsto t\otimes w$ and is extended equivariantly.
With inverse translation on the group ring, $[b]$ evaluates to
$\eta_s(b)$.

To compare the projections integrally, let $T''$ be the same lattice
as $T'$ with trivial action on the second factor. Over $k_n$ form
\[
       \mathcal T_r=\{(t',t'')\in T'\oplus T'' : t'\equiv t''\pmod{p^r}\}.
\]
It is $G_{k_n}$-stable. The diagonal pair with both entries $u\otimes w$
belongs to $\mathbf D(\mathcal T_r)^{\psi=1}$, since the subgroup defining
the \'etale module is still $\ker\kappa$. Indeed
$t\mapsto(t\otimes w,t\otimes w)$ is equivariant on this subgroup,
and the induced map on period invariants commutes with $\psi$.
Apply the integral projection at $k_n$
and the two maps from $\mathcal T_r$. Their reductions into $T'/p^r$ agree,
so functoriality gives
\[
 \mathfrak h_n^{T'}(u\otimes w)\bmod p^r
                =(z_n\bmod p^r)\otimes w .
\]
Corestrict and use compatibility of the projections. This proves
\eqref{eq:ordinaryjet} for every $r$, hence integrally by $p$-adic
separatedness of the finitely generated $\Zp$-module $H^1(\Qp,T')$.

After inverting $p$, restrict \eqref{eq:ordinaryjet} to $k_m$.
Restriction of corestriction sums the conjugates of
$\mathfrak h_m(u\otimes w)$, giving exactly \eqref{eq:dualrestriction}.
Restriction is injective over $E$ by corestriction. Thus analytic
and ordinary specialization agree over $E_s$. Applying $1-\vphi$
in the germ gives the asserted first-order value.
\end{proof}

\begin{lemma}\label{lem:eval}
In the target fiber the map
\begin{equation}\label{eq:eval}
                 y\longmapsto b_\chi^{-1}e_\chi c_m(y)
                   \quad\text{in }D_0\otimes E
\end{equation}
is an isomorphism for high $\chi$. Under Lemma~\ref{lem:germs}
it is the dual exponential for $N$ after restriction to $k_m$ and
removal of the Gauss basis, up to a nonzero scalar.
\end{lemma}

\begin{proof}
Compute on a fixed finite list of sections $y=(1-\vphi)z$ with
$\psi z=z$ giving bases as above. The $\vphi z$ term is killed by
$e_\chi$ by \eqref{eq:trace}. For the individual level projection use
$[cz,0]$ with $c=p^{-m}\log_p\kappa(\gamma_m)$ as above.
For restriction of the specialization at $\chi$ we must further
sum the translates weighted by $\chi^{-1}$, by
\eqref{eq:dualrestriction} at $s=0$.
In the differential period module at a sufficiently large $j\ge m$
only the constant term in $t$ contributes to $\gamma_m$-coinvariants.
On $t^i$ for $i\ne0$ the multiplier has infinite order and the action
on $k_j$ has finite order. On the constant term the projection is
normalized trace to $k_m$. Iteration of \eqref{eq:trace} gives $c_m(z)$.
Dividing the cocycle coordinate by $\log_p(\kappa(\gamma_m))$ gives
$p^{-m}c_m(z)$ for the individual projection, and hence
$|G_m|p^{-m}e_\chi c_m(z)$ after the weighted sum. This explains
the common scalar in \eqref{eq:eval}. All evaluations here use a
fixed annular model containing the chosen basis sections. On the
$\chi$-line the group ring acts by evaluation, which extends by
continuity on closed subannuli. This defines the map on the fiber
without evaluating every Robba-ring element at a fixed point.

For invertibility, the Tate dual of $N$ has filtration jump $-1$, so
the source of its exponential at the opposite twist has dimension
$2g$. Its crystalline fixed space is zero for high conductor. Indeed
after inverting $t$ it has the periods of the Tate dual of $D$, whose
potentially semistable inertia action factors through a fixed finite
quotient. A character of sufficiently large conductor cannot cancel
that action. The fundamental sequence makes the exponential injective,
and Lemma~\ref{lem:germs} gives target dimension $2g$.
Exponential duality \cite[Proposition 2.16 and Theorem 2.21]{Na}
proves the assertion.
\end{proof}

\subsection*{The first derivative}
For a de Rham representation $Y$ over $k=k_m$ put
\[
 H^1_e(k,Y)=\ker\bigl(H^1(k,Y)\longrightarrow H^1(k,\Be\otimes Y)\bigr).
\]
Suppose $H^0(k,\Be\otimes Y)=0$. For a first-order cocycle
$z_s=z_0+sz_1$ in the inverse deformation with $[z_0]\in H^1_e$,
write $z_0=du$ over $\Be$. Define $\jet z_s$ by passing
$(z_s-d_su)/s$ to $H^1(k,\BdR\otimes Y)$ and using the isomorphism
from $D_{\dR,k}(Y)$ that takes $v$ to the class of
$\sigma\mapsto\log_p\kappa(\sigma)v$. Here and below we write
$D_{\dR,k}(Y)$ for the de Rham realization over $k$.
Uniqueness of $u$ and the coboundary formula imply well-definedness.
In particular
\begin{equation}\label{eq:modF}
              \jet z_s\bmod\Fil^0=\log_{\BK}[z_0].
\end{equation}
Indeed the residual cocycle is
$z_1(\sigma)+\log_p\kappa(\sigma)\sigma u$. Modulo
$\BdR^+\otimes Y$ the first term vanishes and the class of $u$ is
invariant. This class is exactly the inverse exponential by the
fundamental sequence
\[
 0\longrightarrow\Qp\longrightarrow\Be
              \longrightarrow \BdR/\BdR^+\longrightarrow0 .
\]
Under the de Rham isomorphism the map in degree one to the quotient
is reduction modulo $\Fil^0$, as is seen on the constant coefficient
of the filtered period module.

For $V$ we use \cite[Examples 3.10.1 and 3.11]{BK} and
\cite[Section 1.34]{Nek}. The local Kummer image of the $p$-adic
completion of $B(k)$ tensored with $\Qp$ equals both $H^1_e(k,V)$
and $H^1_f(k,V)$. Its inverse exponential is the point logarithm
onto $D_{\dR,k}(V)/\Fil^0$. Since $H^0(k,V)=0$, injectivity of the
exponential implies $H^0(k,\Be\otimes V)=0$. These facts hold also
for the dual variety.

\begin{proposition}\label{prop:der}
In \eqref{eq:eval}, $J(\chi)$ is the dual exponential up to a common
nonzero normalization. Its image is $F_E=F\otimes E$ and its kernel
is the finite local condition. If $z_s$ is a section with finite
specialization, the coefficient of $s$ of its image under $J$ is
\begin{equation}\label{eq:der}
               u_\chi b_\chi^{-1}\jet z_s,\qquad u_\chi\in E^\times ,
\end{equation}
where the cohomology class on the right is restricted to $k_m$.
In particular the derivative from the kernel to the cokernel is an
isomorphism.
\end{proposition}

\begin{proof}
Functoriality of the dual exponential and Lemma~\ref{lem:eval} give
the value of $J$. Duality with the exponential for $V^\vee(1)$ and
local Kummer orthogonality give the kernel and image. A section with
zero image in the fiber maps in the free cohomology germ of $N$
to $s$ times a class with unique reduction. Over $\Be$ the two
$B$-pairs agree and their map is the identity. The image of this
reduction is computed by subtracting $d_su$ and dividing by $s$.
Indeed multiplication by $s$ from cohomology of the special
$\Be$-part to cohomology of its deformation is injective by the
degree-zero vanishing. Comparison with differential periods
\cite[Theorem 2.21]{Na} therefore gives \eqref{eq:der}. The section
being differentiated vanishes in the target fiber, so derivatives
of target coordinates do not enter. The quotient by $F_E$ gives
the Kummer logarithm by \eqref{eq:modF}, an isomorphism on this
character line.
\end{proof}

\subsection*{Transport to a common character}
Fix $\xi$ trivial on $\Delta$ and of conductor dividing $p^a$, and
adjoin its values to the fixed coefficient field. On \eqref{eq:cosets}
define
\[
 T_\xi\bigl((1+\pi)^b\vphi^a y\bigr)
       =\xi(b)(1+\pi)^b\vphi^a y .
\]
Refining the decomposition does not change this operator. It commutes
with $J$, preserves the bounded source, and is semilinear for the
substitution $[u]\mapsto\xi(u)[u]$, since $u$ permutes the cosets
by multiplication. The substitution $1+T\mapsto\xi(\gamma)(1+T)$
preserves sufficiently thin outer annuli and bounded Laurent series.
The operator carries the germ at $\chi\xi$ to the germ at $\chi$ and
preserves $s$.

\begin{lemma}\label{lem:move}
In the coordinates \eqref{eq:eval}, $T_\xi$ on the target fibers is
the identity for all sufficiently high $\chi$. It has the same effect
on first coefficients of sections with zero value.
\end{lemma}

\begin{proof}
It suffices to test a fixed finite basis of sections. At level $m$
the $b$-summand has constant term $\zeta_m^b z_b$ with
$z_b\in k_{m-a}\otimes D_0\otimes E$. Take $m>2a+2$, large enough
for all evaluations. Use a fixed embedding $k_m\hookrightarrow E$ and
the induced multiplication map $q:k_m\otimes E\to E$. We compare
the two character lines only after applying $q$.

For a unit $d$ modulo $p^a$ one has
$\chi(1+p^{m-a}v)=q(\zeta_a)^{dv}$, by primitivity and the group
law on these last digits. In the sum for $q(e_\chi c_m(y))$ group
the terms above $u\bmod p^{m-a}$ using the lifts $u(1+p^{m-a}v)$.
The last digits give a factor
\[
              \sum_{v\bmod p^a}q(\zeta_a)^{(bu-d)v}.
\]
It vanishes unless $bu\equiv d\bmod p^a$. On surviving terms
$\xi(b)=\xi(d)\xi(u)^{-1}$. The same last digits work for $\chi\xi$.
Consequently
\[
 q(e_\chi c_m(T_\xi y))=\xi(d)q(e_{\chi\xi}c_m(y)),\qquad
 q(b_\chi)=\xi(d)q(b_{\chi\xi}).
\]
The second equality is the scalar calculation with $1+\pi$.
Both Gauss sums are nonzero. Dividing proves the fiber assertion.
A vanishing section is $s$ times a germ, so the assertion on first
coefficients follows.
\end{proof}

\section{Algebraic splittings and cyclotomic heights}\label{sec:split}

For an abelian variety $X$ in characteristic zero denote its universal
vector extension by $X^\natural$. Write
\[
 D_X=\Lie X^\natural,\qquad
 F_X=\ker(D_X\to\Lie X).
\]
These are de Rham homology and its zeroth filtration step. For a
polarization use the alternating form $\omega$ on $D_X$. Write
$\PP_X$ for the rigidified Poincar\'e $\Gm$-torsor. A point of its
fiber at $(x,y)$ is a lift of $x$ to the extension $G_y$ classified
by $y\in X^\vee$. There are two compatible laws of addition, one
in each variable. We will write $+_1,+_2$ for these laws and $n_i$
for multiplication by $n$ in direction $i$.

\subsection*{Functorial complements}
Choose a retraction $D_B\to F_B$ commuting with all geometric
endomorphisms over $\Qb$. Such a retraction exists by semisimplicity of
$\End^0_{\Qb}(B)$. Its defining equations are linear and Galois stable,
so averaging the conjugates gives one defined over $\Q$. If $U'$ is
its kernel, define $b:U'\to F_B$ by
\[
              \omega(bx,y)=-\tfrac12\omega(x,y)
                           \qquad (x,y\in U').
\]
The pairing between $F_B$ and $U'$ is perfect. Taking Rosati adjoints
shows that $b$ commutes with all endomorphisms. Its graph $U$ is an
isotropic complement, since the two cross terms cancel $\omega(x,y)$.
Take products and images under idempotents and transport through
isogenies. This gives complements $U_X$ on all isogeny factors of
powers of $B$. Any morphism between these factors is a matrix of
geometric endomorphisms after composing with the inclusions and
projections. Hence the choices respect every such morphism, including
changes of presentation. They commute with conjugation. They are
isotropic for every polarization, since a second polarization is the
first composed with a rational endomorphism. On duals use orthogonal
complements.

\subsection*{The logarithm of a rigidified torsor}
Fix the branch $\log_p p=0$. A lift $y^\natural$ of $y$ determines
an invariant differential $\theta_{y^\natural}$ on $G_y$ restricting
to $d\log$ on $\Gm$. Changing the lift by a vertical vector adds the
corresponding invariant differential of $X$. We use the description
of the Poincar\'e connection in \cite{Col}. For explicit formulas
identify the dual using a principal polarization and choose a
symplectic frame $(z,t)$ with $F_X=\{z=0\}$. Our sign convention is
\[
 \omega((z,t),(z',t'))=t^{\mathsf t}z'-z^{\mathsf t}t'.
\]
For a lift $W\in X^\natural$ of $w$ and a sufficiently small
$q\in\Lie X^\vee$, the horizontal lift in the second variable is
\begin{equation}\label{eq:horizontal}
 S(W,q)=\exp_{G^\vee_w}\bigl((d\pi,\theta_W)^{-1}(q,0)\bigr),
\end{equation}
where $G^\vee_w$ denotes the extension of $X^\vee$ over $w$.
This is additive in $q$. It is also additive in $W$ wherever the
expressions converge, since the two lifts have the same projection,
second differential and initial value.

Let $\Theta$ denote the connection on the pullback to the two vector
extensions. In logarithm coordinates $l,l'$ its mixed curvature is
$\omega(dl,dl')$ by \cite[Theorem 1.1 and Sections 3--4]{Col}.
The second component of $S^*\Theta$ is zero. Differentiating the first
component in a second direction $v$ gives $-\omega(dl,v)$, and that
component vanishes at $l'=0$. Hence
\begin{equation}\label{eq:change}
 S^*\Theta=-\omega(dl,l'),\qquad
 \log_p(R/S)=Y+\omega(l,l'),\qquad
 Y=\theta_{y^\natural}(\log_{G_y} R).
\end{equation}
Here $R$ lies above $(x,y)$, and $l,l'$ are logarithms of the
chosen vector lifts. The quotient denotes the unique scalar in a
torsor fiber. The second equality follows by integrating at fixed
second argument from the rigidification. These identities are local
on logarithm disks.

Take the lift of $y$ whose logarithm belongs to the dual complement.
It exists uniquely, since the logarithm on the vector kernel is the
identity. Denote the resulting local value on $R$ by $t_U(R)$.
For an arbitrary lift the change of differential gives
\begin{equation}\label{eq:tU}
           t_U(R)=Y+\omega(l,\Pi_F l'),
             \qquad \Pi_F:D_X\to F_X\ \text{along }U_X .
\end{equation}
On the two chosen complements the form in \eqref{eq:change} vanishes
by isotropy. The section there is horizontal in both directions.
Uniqueness of the normalized section gives symmetry on transposition.
The computation also holds for a general polarization by isogeny.

Over a finite $p$-adic field $k$ one first uses the ordinary group
logarithm on points in compact subgroups. To extend the splitting to
$G_y(k)$, take a multiple of the projection in the image of a small
compact open subgroup, lift into that subgroup and account for the
remaining scalar by $\log_p$. Divide by the multiple. Agreement on
compact torus elements makes this independent of all choices.
Multiplication in both arguments thus extends symmetry, biadditivity
on the torsor, and compatibility with pullback from small disks.
These identities commute with finite extension.

\subsection*{Global normalization}
At a finite place $v\nmid p$ use the splitting with value
$-\log_p(\#\kappa_v)\ord_v(a)$ on a scalar $a$, and value zero on
bounded elements of $G_y(L_v)$, where $\kappa_v$ is the residue field.
For clarity, a bounded element is one lying in a compact subgroup.
A compact open subgroup maps to an open subgroup of the compact
abelian base. Taking a multiple and subtracting a lift into this
subgroup defines the scalar valuation of any element, divided by the
multiple. This rational valuation is independent of the subgroup
and lift. Its kernel consists of the bounded elements. Indeed the
unit group is compact and a cyclic group whose multiples of some
fixed order have compact closure has compact closure itself.

Boundedness is symmetric in the two variables. On small compact
neighborhoods of the origins choose a frame respecting the two axes.
The two addition and inverse factors are units by continuity, so
boundedness in either direction is the unit condition on the frame
coordinate. Multiplying in the two directions brings the base points
into these neighborhoods. Each multiplication is an isogeny on the
relevant extension, either group multiplication or a map inducing
the identity on the base and a power on the torus. Properness of
these finite maps reflects boundedness. This proves symmetry and
also gives the second addition law for the valuation splitting.

For $x,y$ defined over a number field $L$, choose any $L$-rational
lift $R$ in the fiber and put
\begin{equation}\label{eq:height}
 h_{X,L}(x,y)=
 \sum_{v\mid p}\Tr_{L_v/\Qp} t_U(R_v)
 -\sum_{v\nmid p,\ v\ {\rm finite}}\log_p(\#\kappa_v)\ord_v(R_v).
\end{equation}
For varieties and complements defined over $L$, the first sum
equivalently sums the conjugate local values over the embeddings
$L\hookrightarrow\Qb\hookrightarrow\Cp$, transporting all the data.
Outside finitely many places a fixed lift is integral in a good model.
The product formula applied to the rational norm of a scalar shows
independence of $R$. The two laws give bilinearity. The construction
is symmetric under duality, is adjoint under morphisms and scales by
$[L':L]$ over $L'/L$. At a place away from $p$ the latter assertion
uses the ramification degree for the valuation and the residue degree
for the logarithm. This is the biextension construction of
\cite{MZ}. We take $h_m=h_{B,L_m}$.

The group $\LL_p=\log_p(\Qb^\times)\subset\Cp$ is a $\Q$-vector
space because algebraic scalars admit roots. Write brackets for
classes modulo $\LL_p$. On algebraic arguments
$b_U(x,y)=[t_U(R)]$ is independent of the algebraic lift. We will use
\begin{equation}\label{eq:sum}
 [h_{X,L}(x,y)]=\sum_{\sigma:L\hookrightarrow\Qb}
                           b_{U^\sigma}(x^\sigma,y^\sigma).
\end{equation}
All terms away from $p$ vanish in this quotient.

\section{The height detected by the derivative}\label{sec:height}

For $B/\Q$ keep the complement $U$ just constructed, and also denote
its base change to $\Qp$ by $U$. Use the de Rham comparison to view
$D_0=F\oplus U$. Write $\pr_F$ for the first projection. A local
comparison will let us use an algebraic splitting without imposing
a Frobenius condition on it.

\begin{lemma}\label{lem:extension}
Let $k/\Qp$ be finite, $y\in B^\vee(k)$, and $Y=V_pG_y$, so that
\[
       0\longrightarrow\Qp(1)\longrightarrow Y
                  \longrightarrow V\longrightarrow0 .
\]
This sequence splits uniquely over $\Be$, and $Y$ is de Rham with
$H^0(k,\Be\otimes Y)=0$. A bounded $R\in G_y(k)$ has Kummer class in
$H^1_e(k,Y)$. Its inverse exponential in
$D_{\dR,k}(Y)/\Fil^0=\Lie(G_y)_k$ is the group logarithm of $R$.
\end{lemma}

\begin{proof}
By Cartier duality the dual extension twisted by one is the extension
of $\Qp$ by $V_p B^\vee$ classified, up to the fixed pairing sign, by
the Kummer class of $y$. The division pairing is described explicitly
below. This class is in $H^1_e$, hence the sequence splits over $\Be$
and over $\BdR$. Uniqueness follows from
$H^0(k,\Be\otimes V^\vee(1))=0$. The asserted vanishing now follows
from the corresponding vanishings for $V$ and $\Qp(1)$.

For the comparison on points take a finite extension giving
semistable reduction of $B$. On the connected N\'eron model the
line bundle defining $G_y$ extends by closure of a divisor on a
regular scheme. Normalize at zero. The rational isomorphism giving
its multiplication law on the product has vertical divisor. The
special fiber of the product is geometrically integral, so this
divisor is a multiple of that fiber. Restriction to zero shows that
the multiple is zero. Thus the law extends and its identities hold
by density. The extended group is smooth with semiabelian special
fiber.

The formal completion at the identity has finite height. The exact
sequence of formal groups induces an exact sequence of their rational
Tate modules. To lift a torsion point, first lift by formal smoothness
and then correct its multiple by a root in the formal torus over the
algebraic closure. The transition maps are surjective. Map this
sequence to the one for the generic Tate modules. On the de Rham
quotients the outside arrows identify the tangent spaces by
\cite[Examples 3.10.1 and 3.11]{BK}. Strictness of the filtered
comparison gives the middle identification. The formal exponential
comparison in the same examples proves the assertion near the
identity. Multiplication extends it to bounded elements. Galois
equivariance and restriction followed by corestriction descend the
identification and the cohomological equality to $k$.
\end{proof}

In the canonical $\Be$-splitting write
$D_{\dR,k}(Y)=(D_0\otimes k)\oplus k$. In these coordinates
\begin{equation}\label{eq:ell}
 \Fil^0 D_{\dR,k}(Y)=\{(f,\ell_y(f)): f\in F\otimes k\},
 \qquad \ell_y(f)=\vp\pair{f}{\log y},
\end{equation}
where $\vp\in\{1,-1\}$ depends only on the duality convention.
Indeed, if $du$ is the Kummer cocycle of $y$ over $\Be$, the invariant
lift of one in the dual extension is the original lift minus $u$.
A filtered lift then has middle coordinate $u$ modulo the positive
lattice, hence $\log y$ modulo the filtration. Dualizing gives
\eqref{eq:ell}, as in \cite[Sections 3.2--3.4]{Nek}.

For a bounded $R$ over $(x,y)$ let $(w,c_U(R))$ represent
$\log_{G_y}R$ with $w\in U\otimes k$. The representative is unique
by \eqref{eq:ell}.

\begin{lemma}\label{lem:correction}
There exists a single $\Qp$-bilinear form $C$ on
$\Lie B_{\Qp}\times\Lie B^\vee_{\Qp}$ such that over every finite
$k/\Qp$ and for every bounded $R$ one has
\begin{equation}\label{eq:correction}
                c_U(R)=t_U(R)+C(\log x,\log y).
\end{equation}
\end{lemma}

\begin{proof}
We check transposition for $c_U$. Boundedness of a lift $R$ at
$p$ is symmetric in the two variables. Indeed the proof in
Section~\ref{sec:split} uses only a small frame with unit addition
factors and finiteness of the maps given by multiplication in either
variable. Both properties hold over $k$ as well. We can therefore
apply Lemma~\ref{lem:extension} in both directions.

Take the Tate realization of the
one-motive $[\Z\to G_y]$, $1\mapsto R$. Its graded pieces are
$\Qp,V,\Qp(1)$. Lemma~\ref{lem:extension} splits it uniquely over
$\Be$ with its given graded identifications. In these coordinates
$(1,w,c_U(R))$ lies in $\Fil^0$, by the filtered lift calculation
just used, now applied to the class of $R$.

Here is the pairing with the transposed one-motive. At level $n$
a representative $(a,r)$ consists of $a\in\Z$ and $r$ over $(u,y)$
with $n_1r=a_1R$, modulo $(a,r)\sim(a+n,r+_1 R)$. On the transpose
take $(b,r')$ with $r'$ over $(x,v)$ and $n_2r'=b_2R$. For any
$z$ above $(u,v)$ take the product of ratios
\[
                      \frac{b_2 r}{n_2 z}\ \frac{n_1 z}{a_1 r'} .
\]
The numerator and denominator of each ratio belong to the same fiber.
The scalar of $z$ cancels and interchange of the two addition laws
makes the $n$-th power one. In the first change of representative
replace $z$ by $z+_1r'$, and in the second by $z+_2r$. These
substitutions show invariance. Adding the auxiliary lifts in the
respective direction proves bilinearity. Under transition from $pn$
to $n$ multiply $z$ by $p$ in both directions, which raises the
pairing to its $p$-th power. The middle pairing is the Weil pairing
up to convention, and the pairings on the two extremes have opposite
signs. This gives perfect duality and the dual extension used above.

By uniqueness the two splittings identify the pairing with the graded
pairing. The filtered lifts pair to zero, since
$\Fil^0D_{\dR,k}(\Qp(1))=0$. The middle terms pair to zero by
orthogonality of the complements, so the two central coordinates agree.

At fixed $y$, the two linear functionals defining $c_U$ and $t_U$
on $\Lie G_y$ agree on the torus. Their difference descends to a
$k$-linear functional $d_y$ on $\Lie B$. Define $d_x^\vee$ on
$\Lie B^\vee$ by transposing. The preceding calculation gives
\[
                 d_y(\log x)=d_x^\vee(\log y)
\]
whenever the pair has a bounded lift. To see this for an arbitrary
pair, take a lift $R$ over $k$. A compact open subgroup of $G_y(k)$
maps onto an open subgroup of $B(k)$, so for some $n>0$ there is a
bounded lift $R'$ of $nx$. After a finite extension multiply $R$ by
an $n$-th root of the scalar $R'/[n]_1R$. Its $n$-fold multiple is
bounded, hence so is the adjusted lift. The two functionals commute
with extension by uniqueness of the splittings, and the displayed
equality descends to $k$. Equivalently the difference at $(x,y)$
is $(c_U(R')-t_U(R'))/n$, independent of the multiple and lift
because both functionals agree on scalars.

Choose $x_i$ and $y_j$ over $\Qp$ with logarithms forming tangent
bases, using the local exponential. Define $C$ on the basis pairs
by $C(\log x_i,\log y_j)=d_{y_j}(\log x_i)$. Over any $k$, first
expand $\log y$ in the second basis using $d_{x_i}^\vee$, then
expand $\log x$ in the first using $d_y$. This proves
\eqref{eq:correction} with the same matrix over every $k$.
\end{proof}

\subsection*{Reciprocity at the unique place above \texorpdfstring{$p$}{p}}
Write $k=k_m$ and $\Tr=\Tr_{k/\Qp}$, extended on the separate
coefficient factor. We take $m$ sufficiently large that $L_m$ is
totally imaginary.

\begin{proposition}\label{prop:height}
Let $x\in B(L_m)\otimes E$, $y\in B^\vee(L_m)\otimes E$.
Suppose a global class $z_s$ for the action
$\rho_V(1-s\log_p\kappa)$, unramified outside a finite set, reduces
to the Kummer class of $x$. Then
\begin{equation}\label{eq:global}
 h_m(x,y)=-\Tr\bigl(\ell_y(\pr_F\jet(\loc_p z_s))\bigr)
                     -\Tr C(\log x,\log y).
\end{equation}
Here $\ell_y$ is extended linearly in $y$.
\end{proposition}

\begin{proof}
Fix first an actual $y$, and take the extension $Y=V_pG_y$ over
$L_m$. For an actual $x$ choose a global lift $R$ over $(x,y)$,
which is possible since a multiplicative torsor over a field is
trivial. Its rational local valuations vanish almost everywhere.
Clear their denominators by a multiple in the first direction, and
take a further multiple principalizing the associated fractional ideal
by finiteness of the ideal class group. Correct by a scalar with the
opposite valuations. The resulting lift of a multiple of $x$ is
bounded at every finite place.

Divide the Kummer class by the multiple and extend linearly in $x$.
This gives $r\in H^1(L_m,Y\otimes E)$ above $x$, locally in $H^1_e$
at $p$ and zero at finite places away from $p$. The latter assertion
uses the open pro-$\ell$ subgroup in a compact group at residue
characteristic $\ell\ne p$, since a finite quotient disappears after
tensoring with $\Qp$. By \eqref{eq:height} and
\eqref{eq:correction}, the trace of the central coordinate of
$\log_{\BK}(\loc_p r)$ in the representative with first coordinate
in $U$ is
\begin{equation}\label{eq:tracec}
                      h_m(x,y)+\Tr C(\log x,\log y).
\end{equation}

Write $Y_s,V_s$ for the inverse deformations. Adjust cocycles by a
coboundary so that $r,z_s$ have equal projections to $V\otimes E$.
Use the exact sequence
\[
 0\longrightarrow sE(1)\longrightarrow Y_s\longrightarrow
       (Y\otimes E)\times_{V\otimes E}V_s\longrightarrow0 .
\]
The obstruction to lifting their joint class is in $H^2(G_{L_m,S},E(1))$
for a sufficiently large finite set $S$. Away from $p$ one has
$H^0(L_{m,v},V)=H^1(L_{m,v},V)=0$ by local torsion finiteness for
the variety and its dual, local duality and the Euler characteristic.
It follows that $H^1(L_{m,v},V_s)=0$. The vanishing in degree zero
shows that the two vanishing local classes have zero fiber product
class. Thus the obstruction is supported at $p$ alone. The Brauer
reciprocity sequence for $S$-integers gives an injection in degree two
into the sum of the local groups, with sum of invariants zero. Indeed
the class group contribution to the inverse limit of the Kummer
sequences is finite and disappears over $E$. Since there is only one
place left, the obstruction vanishes. Choose a lift $r_s$.

In the canonical splitting of Lemma~\ref{lem:extension} we have
$\jet(\loc_p r_s)=(\jet(\loc_p z_s),a)$ with $a\in k\otimes E$.
The scalar $a$ comes from
\[
 H^1(k,\Be(1))\longrightarrow H^1(k,\BdR(1))\simeq k
\]
after scalar extension. We show that it has trace zero. In the
quotient $(\BdR/\BdR^+)(1)$ the class of $a\log_p\kappa$ has zero
boundary, because it lifts to $\Be(1)$. Compatibility of the boundary
and cup product identifies this boundary up to sign with
$\log_p\kappa\cup\exp_{\Qp(1)}(a)$. Its local invariant is
$\pm\Tr(a)$ by local reciprocity. For small $a$ this is the identity
$\log_p N_{k/\Qp}(\exp a)=\Tr(a)$, and linearity gives the general case.

By \eqref{eq:modF} the class of the derivative modulo the filtration
equals the inverse exponential of $r$. Subtracting the filtered
element of \eqref{eq:ell} with first component $\pr_F\jet(\loc_p z_s)$
leaves central coordinate $a-\ell_y(\pr_F\jet(\loc_p z_s))$.
Take traces and compare with \eqref{eq:tracec}. Linearity in $y$
concludes the proof.
\end{proof}

\section{Global classes and the upper bound}\label{sec:upper}

Let $S$ contain the bad primes of $B$, $p$ and infinity. Put
$\Lambda=\Zp[[\Gamma]]$ and $\mathbb T=T_pB\otimes_{\Zp}\Lambda^\iota$,
where the second factor has inverse tautological Galois action.
By Shapiro its cohomology over $G_{\Q,S}$, and locally at $p$, is
Iwasawa cohomology with corestriction as transition.

\begin{lemma}\label{lem:control}
The groups in degrees one and two are finitely generated over
$\Lambda$. After inverting $p$ and taking a component, specialization
at every sufficiently high $\eta$ surjects in degree one onto
\[
                 H^1(G_{\Q,S},V\otimes E(\eta^{-1})).
\]
The same holds locally at $p$.
\end{lemma}

\begin{proof}
Cohomology of the finite coefficient quotients is finite, so passage
to the inverse limit gives compact groups, with vanishing derived
limit in the preceding degree. Reduction by $T=[\gamma]-1$ embeds
the quotient of each group into cohomology with coefficients
$\mathbb T/T\mathbb T$. This is finite over $\Zp$ by reduction
modulo $p$ and compact Nakayama. Apply compact Nakayama again over
$\Zp[[T]]$. Taking $\Delta$-components only after inversion of $p$
avoids integral idempotents at $2$.

After a finite constant extension the cokernel in degree one is the
kernel of $T-(\eta(\gamma)-1)$ on degree two. A nonzero bounded series
annihilates the entire torsion submodule on the component. It is
nonvanishing sufficiently near the boundary. The torsion-free quotient
embeds in a finite free module by clearing denominators and remains
torsion-free under constant extension. Thus the kernel is zero
uniformly at high conductors.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:upper}]
Choose global generators $z_1,\ldots,z_h$ on the component. Localize
at $p$ and apply $1-\vphi$ to their Fontaine representatives. In the
basis of Lemma~\ref{lem:bounded} their columns form a matrix
\[
                    X\in\Mat_{2g\times h}(\Eb(\Gamma)).
\]
By inflation and restriction the specialized global group in
Lemma~\ref{lem:control} is the $\eta$-space of cohomology over $L_m$.
Kummer classes of global points lie there since they are unramified
at good primes away from $p$. For each $x_i$ at $\eta_i=\chi\xi_i$
choose a coefficient column $a_i$ giving its class in the specialized
generators. Enlarge $E$ at this level to contain the finitely many
coefficients. Local finiteness gives $X(\eta_i)a_i\in\ker J(\eta_i)$.

Form $X_i$ by applying $T_{\xi_i}$ to the sections of $X$ and
writing them in the bounded basis. These matrices are defined over
a fixed finite extension containing all values of the $\xi_i$.
Commutation with $J$ gives
\[
                        X_i(\chi)a_i\in\ker J(\chi).
\]
Apply Lemmas~\ref{lem:lift} and~\ref{lem:graph} using
Proposition~\ref{prop:der}. We obtain lifts $a_{i,s}$ and one
$E$-linear $A_\chi:U_E\to F_E$. At the original character $\eta_i$
specialize each $z_j$ to $\eta_i(1+s\log_p\kappa)$, take the
combination $a_{i,s}$ and restrict to $L_m$. This gives a global
lift $z_{i,s}$ of the type used in Proposition~\ref{prop:height}.
Localization commutes with this coefficient change. By
\eqref{eq:ordinaryjet} and Lemma~\ref{lem:germs}, its local column
before transport is exactly $X(\eta_i,s)a_{i,s}$, including its
coefficient of $s$.

Lemma~\ref{lem:move} transports the first coefficients back to
$\eta_i$ in the same target coordinates. Both the Gauss basis and
$u_{\eta_i}$ in \eqref{eq:der} multiply the two components by the
same factor. The derivative lies on the $\eta_i$-line, since after
passage to $\Be$ its constant term vanishes, so division by $s$
removes the first-order part of the twisting character. By
\eqref{eq:modF}, on restoring the line we obtain
\[
        \pr_F\jet(\loc_p z_{i,s})
                   =(1\otimes A_\chi)(\log x_i).
\]
The formula includes a zero localization. No injectivity of
localization on global points was used.

In rational tangent bases, \eqref{eq:global} now gives a common matrix
$H\in\Mat_{g\times g}(E)$ with
\begin{equation}\label{eq:matrix}
 h_m(x_i,\lambda y_i)=
       \Tr_{k_m/\Qp}\bigl((\log x_i)^{\mathsf t}H\log(\lambda y_i)\bigr).
\end{equation}
The matrix absorbs the sign, $A_\chi$, the pairing and $C$.
Each embedding in the trace acts only on $k_m$, taking point logarithms
to logarithms of conjugates and fixing the coefficient factor. Since $x_i,y_i$ have
algebraic coefficients, all heights in \eqref{eq:matrix} belong to
$\klog_m(H_{11},\ldots,H_{gg})$. Adjoining these $g^2$ entries gives
the bound.
\end{proof}

\section{Independence of heights in different character spaces}\label{sec:lower}

Fan and Wan obtain joint independence with a unit-root splitting at
good ordinary primes \cite[Proposition 18.1]{FW}. He and Jian treat
the vector-extension logarithms at every prime by translating torsion
on the original variety \cite[Theorem 1.3]{HJ}. For elliptic curves
over $\Q$, Stefansson proposes joint independence with Bernardi heights
at good $p\ge5$ and good $p=3$ with $3\mid a_3$
\cite[Proposed Theorem 1]{Stef}.

We use $X$ on both grids. Lemmas~\ref{lem:avoid} and~\ref{lem:disk}
control translated torsion and horizontal lifts for the extra torus
coordinates even at bad reduction. We use the tensor estimates of
\cite{FW} without assuming the conclusions of \cite{HJ,Stef}.

\begin{theorem}[Mixed logarithms]\label{thm:mixed}
Let $(X,\lambda_X)$ be a principally polarized abelian variety of
dimension $d_X>0$ over $\Qb$. Suppose $P\in X(\Qb)$ generates a
Zariski dense cyclic subgroup. Fix an algebraic lift $P^\natural$ and
$\Q$-linearly independent integral Rosati self-adjoint endomorphisms
$\alpha_1,\ldots,\alpha_s$ with $s\ge1$. Put
\[
 Q_a=\lambda_X\alpha_aP,\qquad
 Q_a^\natural=\lambda_X^\natural\alpha_a^\natural P^\natural .
\]
For each $a$ let $R_a$ be an algebraic point of $G_{Q_a}$ above $P$,
bounded at the chosen $p$-adic embedding. In an algebraic basis put
\[
       l=\log P^\natural,\qquad
       Y_a=\theta_{Q_a^\natural}(\log_{G_{Q_a}}R_a).
\]
The $2d_X+s$ entries of $(l,Y_1,\ldots,Y_s)$ are algebraically
independent over $\Qb$.
\end{theorem}

\subsection*{Representing a matrix by one point}
For now let $L/\Q$ be finite Galois with group $G$. Choose points
$P_1,\ldots,P_r$ giving a basis of $B(L)\otimes\Q$ and assume $r>0$.
In $(B^G)^r$, where $B^G$ denotes a product indexed by $G$, put
\[
       R=((P_i^\sigma)_{\sigma\in G})_{1\le i\le r}.
\]
Let $C_0$ be the identity component of the Zariski closure of $\Z R$.
Choose $m_1>0$ annihilating the component group. Then $m_1R$ generates
a dense subgroup of $C_0$ because multiplication by $m_1$ is surjective
on $C_0$.

Choose an isogeny $\pi:X\to C_0$ from a principally polarized variety
over $\Qb$. Indeed quotienting by a maximal isotropic subgroup of the
kernel of a polarization gives a principal polarization on the quotient,
and one may take an isogeny back. Take $P$ over $m_1R$. The closure of
its multiples maps onto $C_0$ by a finite map and therefore equals $X$.
Let $f_i:X\to B^G$ be the projections through $\pi$ and let $\lambda_G$
be the product polarization. Form symmetric rational maps
\begin{equation}\label{eq:beta}
 \beta_{ij}=\tfrac12(f_i^\vee\lambda_G f_j+f_j^\vee\lambda_G f_i)
          =\sum_{a=1}^s c_{ij,a}\beta_a .
\end{equation}
Choose the $\beta_a$ to be an integral basis over $\Q$ of the
span, meaning a rational basis with integral representatives.
This span is nonzero since $\sum_i\beta_{ii}$ is a polarization.
The maps $\alpha_a=\lambda_X^{-1}\beta_a$ meet the hypotheses
of Theorem~\ref{thm:mixed}.

Over a common finite Galois field of definition $L'$ containing $L$ put
\[
 T(\beta)=[L':\Q]^{-1} h_{X,L'}(P,\beta P),\qquad
 T_a=T(\beta_a),\qquad H_{ij}=h_{B,L}(P_i,\lambda P_j).
\]
Adjunction, symmetry and scaling of the heights give
\begin{equation}\label{eq:symbolic}
 m_1^2 H_{ij}=T(\beta_{ij}),\qquad
 m_1^2[H_{ij}]= b_U(P,\beta_{ij}P).
\end{equation}
For the first identity each of the $[L:\Q]$ conjugate summands gives
$[L':L]$ times the same global height before normalization. For the
second, use \eqref{eq:sum} and the local pullback identities at our
one chosen embedding. As the $\beta_{ij}$ span the space, these
equalities give $[T_a]=b_U(P,\beta_aP)$.

\begin{lemma}\label{lem:parameters}
The values $T_a$ are algebraically independent over the field generated
over $\Qb$ by all logarithms of the $P_i^\sigma$. The same is true of
the values of the linearly extended $T$ on any basis over $\Qb$ of
the scalar extension of the span in \eqref{eq:beta}.
\end{lemma}

\begin{proof}
Choose an algebraic lift in the torsor at $(P,\beta_a P)$.
Its local $t_U$ differs from $T_a$ by the logarithm of an algebraic
scalar by \eqref{eq:symbolic}. Correct by such a scalar. The rational
valuation measuring boundedness can then be made zero by multiplying
by a rational power of $p$, which has logarithm zero. This takes at
most a finite extension. Denote the resulting bounded lift by $R_a$.

Take any algebraic $P^\natural$ and its logarithm $l$. Formula
\eqref{eq:tU} gives
\[
                    T_a=Y_a+\omega(l,\Pi_F\alpha_a l).
\]
The second term is a polynomial in $l$ with algebraic coefficients.
Theorem~\ref{thm:mixed} therefore makes the $T_a$ independent over
$\Qb(l)$. Each $\log P_i^\sigma$ is an algebraic linear function of
$l$ by projection and division by $m_1$. Invertible linear changes of
the $T_a$ over $\Qb$ preserve joint algebraic independence.
\end{proof}

\subsection*{Separation by idempotents}
\begin{proof}[Proof of Proposition~\ref{prop:lower}]
Take $L=L_m$, $G=G_m$. We may work on $C_0$, since pullback through
$\pi$ identifies the rational spaces of symmetric maps. Let
$f_{\sigma,x}:C_0\to B$ be the projection with value
$m_1 x^\sigma$ at $m_1R$ for a basis point $x$, extended linearly to
$M_m$ and then to $M_m\otimes\Qb$.

For $h\in H_m$ permute the slots by $(hz)_\sigma=z_{\sigma h}$.
This preserves $C_0$. Every abelian subvariety of a power of $B$
is the image of a rational idempotent by complete reducibility, and
hence is defined over $F_0$. A lift of $h$ fixing $F_0$ carries $R$
to the permuted tuple, since $G$ is abelian. Thus its connected
closure is unchanged. On $C_0$ one has
\[
                    f_{\sigma,x}\circ h=f_{\sigma,hx}.
\]
For rational $x$ evaluate on the dense generator modulo torsion and
clear denominators. A homomorphism sending that generator to torsion
vanishes. The equality extends linearly with no conjugation of scalar
coefficients.

For $x\in M_{m,\eta}$ the map $f_{\sigma,x}$ thus factors on the
right through the character idempotent for $\eta|_{H_m}$.
For $y\in M_{m,\eta^{-1}}$ the symmetric form
\[
 \beta(x,y)=\tfrac12\sum_{\sigma\in G}
  \bigl(f_{\sigma,x}^\vee\lambda f_{\sigma,y}
                +f_{\sigma,y}^\vee\lambda f_{\sigma,x}\bigr)
\]
is supported in the two ordered blocks belonging to this unordered
pair of characters. Dualization of morphisms is extended linearly.
Applying the idempotents on the right and their transposes on the left
therefore isolates the contribution of each unordered pair. For the
indicated list the spans are in direct sum.

Each of the nonempty pairs contributes a nonzero form. To see this,
test the symbolic matrix by the real functional
$\beta\mapsto\pair{P}{\beta P}_\infty$ given by the absolute
N\'eron--Tate pairing on $X$. By adjunction the resulting form on
$M_m\otimes\mathbb R$ is a positive multiple of the sum of the
conjugate polarized real height pairings. It is positive definite
and $G$-invariant. Its complexification pairs each character space
perfectly with its inverse by orthogonality. Consequently in algebraic
bases at least one entry $\beta(x_i,y_i)$ in each indicated block is
nonzero. This test concerns the symbolic linear forms alone.

The chosen forms are linearly independent by the direct sum assertion.
Complete them to a basis and use Lemma~\ref{lem:parameters}.
Equation~\eqref{eq:symbolic} gives the desired independence of
$m_1^{-2}T(\beta(x_i,y_i))=h_m(x_i,\lambda y_i)$ over $\klog_m$.
\end{proof}

\section{The arithmetic tensor criterion}\label{sec:criterion}

We now prove Theorem~\ref{thm:mixed}. We give the precise consequence
of the tensor method used here, then verify its hypotheses. In the
rest of the paper $m$ is an auxiliary mesh parameter independent of
the cyclotomic level. Let $n=2d_X$, $a_*=n+s$, $d=1+a_*+n^2$.
Use $\lambda_X$ to identify the two vector extensions. A tangent
vector in the construction has coordinates
\[
       (x,v,Z,S)\in\Aff^1\times\Aff^n\times\Aff^s\times\Mat_n,
                   \qquad e=(1,0,0,I_n).
\]
The $n$ columns of $S$ are independent, unmarked copies of the
abelian tangent space. They will allow us to keep track of complex
period matrices.

\subsection*{The two finite sets and their markings}
Let $G$ be the fiber product over $X$ of the extensions $G_{Q_a}$
and write
\[
 \mathcal H_X=(G\times_X X^\natural)\times(X^\natural)^n .
\]
The lifts $R_a$ and $P^\natural$, with zeros in the last $n$ slots,
give $\mathcal R_0\in\mathcal H_X$. Mark the group by
$[n_0]\mathcal R_0$ for a fixed positive integer $n_0$ chosen below.
The algebraic tangent coordinates in the torus directions come from
$\theta_{Q_a^\natural}$. Choose a number field $F_1$ containing
$\sqrt{-1}$, all the data, geometric endomorphisms, and the chosen
frames. We allow a fixed finite enlargement before choosing levels.
Fix a complex embedding and a place $v_0$ from the chosen embedding
into $\Cp$.

For $p\nmid N$ the original grid consists of the pairs
\begin{equation}\label{eq:original}
  x=j_0/N,\quad 0\le j_0<N,\qquad
              [N]W=[j_0n_0]\mathcal R_0\quad(W\in\mathcal H_X).
\end{equation}
The comparison grid has labels
\begin{equation}\label{eq:central}
             (j_0,T,\rho,T_{\fr}),\quad
    T\in X^\natural[N],\quad\rho\in\mu_N^s,\quad
    T_{\fr}\in (X^\natural[N])^n .
\end{equation}
The original labels are the reduction modulo $N$ of the Betti
lattice $\mathcal V$ of the one-motive
$[\Z\to G\times X^n]$ given by the projected marking.
Concretely this lattice consists of pairs of an integer and a
logarithm of its multiple of the marking. The vector part is uniquely
determined by its $N$-multiple. Both grids have $N^d$ labels. In
integral period coordinates each is a copy of $(\Z/N\Z)^d$.

Let $F_N$ be the field over $F_1$ generated by the torsion of this
one-motive at $N$, $X[N]$ and $\mu_N$. Then
\begin{equation}\label{eq:fields}
 [F_N:\Q]+|\operatorname{disc}(F_N)|^{1/[F_N:\Q]}=N^{O(1)} .
\end{equation}
Indeed a fixed number of free modules modulo $N$ of bounded rank
gives the polynomial degree bound. Outside a fixed set $\Sigma$ and
primes dividing $N$, multiplication by $N$ on the spread-out group
is finite \'etale and the marked sections are integral. At a local
ramification index $e'$ the different exponent is at most
$e'-1+e'\ord_w(e')$ by evaluating the derivative of an Eisenstein
polynomial after removing the unramified part. Since $F_N/F_1$ is
Galois, $e'$ divides its degree. The root discriminant is bounded by
that of $F_1$ times $[F_N:F_1]\prod_{\ell\in\Sigma\ {\rm or}\ \ell\mid N}\ell$.

\subsection*{A form of the tensor exclusion}
Write $H=H_1(X(\C),\Q)$, $\mathcal G=\MT(H)$, $h=\dim\mathcal G$.
In tensor degree $k\ge2$ put
\begin{equation}\label{eq:Dk}
 b_j=\dim_{\C}\Span\{S^{\otimes j}:S\in\mathcal G(\C)\},\quad
 b_0=1,\qquad
 D_k=\sum_{j=0}^k \binom{a_*+k-j}{a_*}b_j .
\end{equation}
We regard matrices here as lists of columns. Let $\tau=2\pi\ie$.
If $C_{\rm alg}$ is the period matrix of the original marked lattice,
the distinguished direction is $\tau C_{\rm alg}^{-1}e$. Its first
coordinate is $\tau$, and its pure matrix is invertible by the
period comparison for $X^\natural$.

We give the numerical conventions to make the use of the external
estimates explicit. Use binary logarithms for sizes. For each fixed
$k$ put
\[
 N=m^k,\qquad R=2^{(\log\log m)^2},\qquad J_0=\lceil mR^{40}\rceil,
 \qquad a_0=(100kd^k)^{-1}.
\]
An admissible sequence consists of levels $m\to\infty$, $p\nmid m$,
and thresholds $D_*>1$ satisfying
\[
   \log R=o(\log D_*),\qquad \log D_*=o(\log m).
\]
At each such pair use $P_{\scal}=mD_*^{2a_0}$ as in
\cite[(3.1)]{FW}. Then $mR^c=o(P_{\scal})$ and
$P_{\scal}R^c=m^{1+o(1)}$ for every fixed $c$. The original shifts
will be fixed at each $m$ before the threshold is chosen. The
polynomial substitutes may depend on the threshold.

A jet at a label
is the algebra of polynomials in the tangent variables truncated
in total degree $<J_0$. A multiplier acts by multiplication on each
jet. A rank fraction means rank divided by the dimension of the
direct sum of jets. For a finite tuple $A$ over $F_N$ write
\[
 L_v(A)=\log\max(1,\max_{a\in A}|a|_v),\quad
 \operatorname{size}(A)=\max_{v\mid\infty} L_v(A)
      +\sum_{v\nmid\infty}\frac{[F_{N,v}:\Q_{v|_\Q}]}{[F_N:\Q]}L_v(A).
\]
Joint size takes all the indicated entries in one tuple.

For use below, complex frequency localization for a matrix $M$ has
the following meaning. In the jet coordinates $\theta+M^{-1}\xi$
of the mesh $\theta\in N^{-1}\Z^d/\Z^d$, one can change the operator
by norm at most $2^{-P_{\scal}R^c}$ for any fixed $c$, so that in
the character jet basis it preserves common frequency boxes of side
$P_{\scal}R^{O(1)}$, apart from a matrix of rank fraction $O(R^{-30})$.
The parts have log norm $P_{\scal}R^{O(1)}$. The boxes are common to
the frequencies on a given register. We use the box construction of
\cite[Lemma 4.2]{FW}, with the tube exponents enlarged as in that
lemma. A character jet of frequency $r$ is the truncated exponential
of $\tau r^{\mathsf t}(\theta+M^{-1}\xi)$.

\begin{proposition}[Tensor exclusion on the marked grid]\label{prop:tensor}
Assume connected Mumford--Tate equality for $X$. Fix $k$ and use the
marked lattice above. Suppose there is one family of original
shifts for all sufficiently large $m$ prime to $p$, independent of
$D_*$. Require the estimates involving $P_{\scal}$ along every
admissible sequence, with this same family of original shifts.
\begin{enumerate}
\item For $\|r\|_\infty\le m$ there are operators $L_r$ over $F_N$
of joint size $mR^{O(1)}$, also with this log norm bound above
$v_0$. At the distinguished embedding they agree with the original
character multipliers to norm $2^{-mR^c}$ for a prescribed large
fixed $c$, up to rank fraction $O(R^{-30})$. At embeddings over
the distinguished embedding of $F_1$ they have complex frequency
localization in the original frame after the Galois relabeling.
\item At each $v\mid v_0$ there are polynomial substitutes
$L_{r,v}(\Lambda_0)$ over $F_N$ in a fixed number of parameters,
of degree and joint coefficient size $P_{\scal}R^{O(1)}$. At a fixed
tuple $\Lambda_p$ over $F_{1,v_0}$ they differ from $L_r$ entrywise
by at most $2^{-30P_{\scal}}$. At integer nodes $j$ of polynomially
bounded size their joint size is $P_{\scal}R^{O(1)}$. At every complex
embedding $\sigma$ they have complex frequency localization after
a common linear relabeling with increment $M_{\sigma,j}^{-1}\xi$,
with $\|M_{\sigma,j}^{\pm1}\|\le m^{O(1)}$.
\end{enumerate}
In both localizations an additional rank fraction $O(R^{-30})$
with log norm $P_{\scal}R^{O(1)}$ is allowed. Then there is no fixed
polynomial tensor $H_*(\Lambda_0)$ over $F_1$ with
\[
 H_*(\Lambda_p)=e^{\otimes k},\qquad
 (\tau M_{\sigma,j}^{-1})^{\otimes k}\sigma(H_*(j))
                      \in W_{\C}
\]
for all the samples, where $W\subset\mathcal V_\Q^{\otimes k}$ is
rational and $0<\dim W<D_k$.
\end{proposition}

\begin{proof}[Derivation from the arithmetic tensor estimates]
We use the finite-place criterion \cite[Propositions 3.6--3.7]{FW}.
Its two additional requirements are the field bound
\eqref{eq:fields} and a sequence of conditioned character matrices
with index bound $D_*$ for the dimension cutoff $D_k$.
We explain why the selection result \cite[Proposition 16.3]{FW}
provides exactly this sequence here.

After a fixed enlargement of $F_1$, let $\Gamma_\ell$ denote the
image of $G_{F_1}$ on $X[\ell]$. By \cite[Theorem A(i)]{CM} and
connected equality, its index in $\mathcal G(\F_\ell)$ is bounded
for large $\ell$. Consequently a polynomial of fixed degree
vanishing on $\Gamma_\ell$ vanishes on the algebraic group, by the
point count for a proper hypersurface of bounded degree.

We claim that for all large $\ell$ the image algebra
\[
 A_\ell=\operatorname{im}\bigl(\F_\ell[\Gamma_\ell]
       \longrightarrow\End_{\F_\ell}(X[\ell])\bigr)
\]
is semisimple with commutant $\End_{\Qb}(X)\otimes\F_\ell$.
In characteristic zero the span of the connected group is the
unital algebra generated by its Lie algebra. It is semisimple
with commutant $\End_{\Qb}(X)\otimes\Q$ by the Hodge description
of endomorphisms of abelian varieties. Choose a basis of the span
consisting of products of
Lie algebra elements, allowing the empty product. Spread out the
group, these elements, the basis and the linear equations defining
its span over a localization of $\Z$. These equations vanish on the group and hence, after reduction,
on $\Gamma_\ell$. Conversely, any linear form annihilating $A_\ell$
vanishes on the group by the point count above. Its differential at
the identity therefore annihilates the Lie algebra. Thus $A_\ell$
contains the Lie algebra and, being a unital algebra, contains all
the reduced basis products. This proves equality of the two spans.
The trace pairing on the basis remains nondegenerate for large $\ell$,
so the radical, which pairs to zero with the entire algebra, vanishes.
The rank of the linear equations for the commutant is also unchanged
outside finitely many primes, giving the asserted commutant.

The map $\alpha\mapsto\alpha P$ is injective modulo torsion by density
and stays injective modulo all large $\ell$ by finite generation over
$F_1$. A proper Kummer image over $F_1(X[\ell])$ would be killed by
a nonzero element of the commutant. The residual image contains
a nonidentity central scalar $c$ by bounded index. For a cocycle $z$,
$(c-1)z(g)=(g-1)z(c)$, so its first cohomology on $X[\ell]$ vanishes.
Inflation and restriction would now make the corresponding multiple
of $P$ divisible by $\ell$ over $F_1$, a contradiction.

In the residual marked lattice, the translations by $u\in X[\ell]$
act on the first abelian coordinate by $v\mapsto v+n_0xu$.
Cartier duality gives the shear on the $a$-th torus coordinate
$v\mapsto\pair{v}{\alpha_a u}_\ell$, with a common sign convention.
Thus commutators give the central vectors
\[
                  \bigl(2n_0\pair{v}{\alpha_a u}_\ell\bigr)_a .
\]
They span all $s$ torus coordinates by the perfect Weil pairing and
independence of the $\alpha_a$ modulo large primes, witnessed by
a fixed nonzero minor. This verifies the residual conditions of
\cite[Lemma 16.1]{FW}. The first coordinate of the complex direction
is nonzero and its pure block is invertible. In each pure degree $j$
the orbit therefore spans $b_j$ dimensions, since right multiplication
by that block is invertible. These are the hypotheses for the
movement estimate \cite[Lemma 16.2]{FW} with cutoff \eqref{eq:Dk}.

First use only the original shifts. At every trial sequence in the
selection argument their complex localization is available at the
trial precision. Conjugation over $F_1$ acts by a linear permutation
of the labels. The proof of \cite[Lemma 3.5]{FW} therefore gives the
conjugation test. No receiving-place polynomial has been used.

Now \cite[Proposition 16.3]{FW} selects levels $m_\nu$ and thresholds
$D_\nu$ satisfying \cite[(3.1)]{FW}. For every automorphic image
$S'$ of its selected subgroup and every rational space $W$ with
$0<\dim W<D_k$, the index $d_W(S')$ of \cite[Section 3]{FW} is at
least $D_\nu$. On this sequence set
\[
          D_*=D_\nu,\qquad P_{\scal}=m_\nu D_\nu^{2a_0}.
\]
Only now apply the second shift estimate, at precisely this precision.
Here $2\le D_k\le d^k$. Indeed each $b_j$ is bounded by the
dimension of the $j$-th symmetric power of the matrix space, so
\eqref{eq:Dk} is bounded by the dimension of the $k$-th symmetric
power of the full space.
Use \cite[Proposition 3.7]{FW} with $b_*=D_k$, the full lattice of
rank $d^k$, and the single rational space $W$ in the statement.
The distance to $W_\C$ at the samples is zero. This gives the
asserted exclusion. In these steps the residual calculations
are at auxiliary primes $\ell$ and the conjugation test is complex.
Reduction of $X$ at the receiving prime enters only in constructing
the shifts, which we treat next.
\end{proof}

\section{Translated torsion and uniform analytic disks}\label{sec:avoid}

\begin{lemma}\label{lem:avoid}
Let $X$ have dimension $d_X$ over a finite extension of $\Qp$ and
let $D'$ be an effective Cartier divisor. For a projective local
proximity function $\lambda_{D'}$ there are constants $c,C$ such
that for every $p\nmid N$ and every $x\in X(\Cp)$,
\[
   \#\{T\in X[N]:\lambda_{D'}(x+T)>c\}\le C N^{2d_X-1}.
\]
The constants are independent of further field extensions.
\end{lemma}

\begin{proof}
Pass to a fixed field giving split semistable reduction. Denote its
valuation ring by $\OO$, residue field by $\kappa_0$, and the connected
N\'eron model by $\mathcal A$. Its special fiber $G_0$ is an extension
of an abelian variety $B_0$ of dimension $b$ by a split torus of rank
$r$, with $b+r=d_X$.

Enlarge $D'$ to the divisor of a nonzero section $s_1$ of a symmetric
very ample line bundle $\mathcal L_0$, using a high power to make
$\mathcal L_0(-D')$ generated. This changes the required upper bound
for proximity by at most an additive constant in the needed direction.
Fix projective norms and a second nonzero section $s_2$ of
$\mathcal L_0$. For sum and difference maps $m_+,m_-$ the theorem
of the square gives
\[
 m_+^*\mathcal L_0\otimes m_-^*\mathcal L_0
       \simeq \pr_1^*\mathcal L_0^2\otimes\pr_2^*\mathcal L_0^2.
\]
Consequently, in a basis $(b_j)$ of sections of $\mathcal L_0^2$,
\begin{equation}\label{eq:square}
            s_1(x+y)s_2(x-y)=\sum_j a_j(x)b_j(y).
\end{equation}
The identification distorts norms by bounded factors on the proper
product. For each $x$ the left side is a nonzero section in $y$,
so the $a_j$ have no common zero. Compactness of the Berkovich
analytification gives a positive uniform lower bound for
$\max_j\|a_j(x)\|$.

Choose an affine open of $\mathcal A$ meeting $G_0$ with a frame
for an extension of $\mathcal L_0^2$ obtained by closure of a divisor.
Use the lattice of sections with nonnegative valuation at the generic
point of $G_0$. It is a full lattice by equivalence of norms on a
finite dimensional space over a local field. Choose its $\OO$-basis
as $(b_j)$ in \eqref{eq:square}. The sections are regular in this
frame by normality, since there are no horizontal poles and the only
vertical prime is $G_0$. Their reductions are independent. A dependence
would make a primitive linear combination divisible by a uniformizer
in the lattice. Independence persists over $\overline{\kappa}_0$ by
geometric integrality. The frame and its inverse have bounded norms
on the integral points of the chart by affinoid compactness.

Divide the sum in \eqref{eq:square} by a coefficient of largest
norm in a scalar frame at $x$. Its reduction is a nonzero element
of the fixed linear system spanned by the reductions of the $b_j$.
For integral $y$ reducing into the chart outside this zero set, the
right side before division is bounded below uniformly. The norm of
$s_2$ is bounded above, so $\lambda_{D'}(x+y)$ is bounded above
independently of $x$.

By \'etaleness of $[N]$, each point of $G_0[N](\overline{\kappa}_0)$
has a unique torsion lift reducing to it in the identity model by
Hensel's lemma. The lifts give a subgroup of order $N^{2b+r}$.
Partition $X[N]$ into its cosets and absorb each representative into
$x$. It remains to count, in $G_0[N]$, the complement of the chart
and the zeros of a varying nonzero member of this fixed system.

Trivialize the torus torsor over a dense affine open of $B_0$.
After shrinking the open and clearing fixed denominators, the
discarded set there is contained in the zero locus of a nonzero
Laurent polynomial of bounded degree in the torus coordinates.
Its coefficients belong to a fixed finite dimensional space of regular
functions on the open. To include the chart complement, take a
nonzero equation vanishing on it in the product chart, clear
denominators of the finitely many generators on the resulting
principal open, and multiply once more by the equation.

Some coefficient is nonzero on the base. Its zero divisor and the
complement of the open have bounded degree. If $b>0$ they contain
$O(N^{2b-2})$ points of $B_0[N]$. Indeed intersect a component of
dimension $j\le b-1$ with $j$ general pullbacks by $[N]$ of
hyperplanes through zero. The base locus is finite and the numerical
class scales by $N^2$, giving $O(N^{2j})$. If $b=0$ there are no
exceptional base points. In every remaining fiber the torsion is a
translate of $\mu_N^r$. For $r>0$, multiplying by a monomial and
applying the polynomial bound on a Cartesian grid gives $O(N^{r-1})$
zeros. For $r=0$ there are none. The discarded fraction is $O(N^{-1})$
in each coset. Summing proves the estimate.
\end{proof}

\begin{lemma}\label{lem:disk}
All prime-to-$p$ torsion points of $X^\natural$ belong to bounded
domains in finitely many vector torsor charts. There is a common
positive radius for the horizontal lift \eqref{eq:horizontal} at
these points, their sums, and sufficiently small translates.
\end{lemma}

\begin{proof}
Cover the proper base by finitely many compact affinoid domains inside
algebraic trivializations of the vector torsor. On the corresponding
domains in the graph of addition the vector discrepancies of the
local sections are bounded, since they are regular. For a torsion
point $W$ of order $N$ add $W$ successively $N$ times using a
suitable frame at each step. The difference between the final
coordinate and $N$ times the original one has norm bounded by the
largest single discrepancy, by the ultrametric inequality. The final
point is zero and $|N|_p=1$, giving a uniform bound. The same
addition calculation allows sufficiently small translates.

On the resulting bounded domains trivialize the Poincar\'e bundle
near the second origin, refining the finite cover. The inverse
$(d\pi,\theta_W)^{-1}$ gives algebraic invariant vector fields for
the exponential in \eqref{eq:horizontal}. On affine generators their
iterates add bounded degree per differentiation, and cost at most
a fixed factor per step in $p$-adic coefficient norm. This follows by
writing each field on generators as polynomials, including the
inverted generators in the list. Division by a multi-factorial in
total degree $j$ costs at most $p^{j/(p-1)}$. Bounded generator values
therefore give a common disk of convergence. Shrink it to keep the
chart denominators nonzero. Uniqueness identifies the sections on
overlaps. The formal addition identities hold on a common smaller
disk for the three arguments. In particular the section acts on the
entire prime-to-$p$ torsion subgroup before any rows are discarded.
\end{proof}

\subsection*{Order of the fixed choices}
Start with a principal affine open in $X$ trivializing the vector
torsor. Choose a torus coordinate for the Poincar\'e torsor on the
open where $h(w,y)\ne0$ near the first chart times the second origin.
We may arrange $h(w,0)=1$ and a frame equal to the rigidification
there. Indeed trivialize at the generic point along this zero section,
shrink the first chart and divide by the restricted unit. All choices
so far are independent of the marked point.

Apply Lemma~\ref{lem:avoid} to the initial boundary. Apart from
a fraction $O(1/N)$ the first chart generators at torsion labels are
uniformly bounded, by writing the functions with poles along that
boundary. The bounds on a finite set of affine generators cut out
a compact affinoid domain containing the retained projections.
On its intersections with the domains of Lemma~\ref{lem:disk}, the
transition functions of the vector torsor are regular and bounded.
Thus the vector coordinates of the retained lifts are uniformly
bounded in the initial chart as well.

Write $W=T+\exp_{X^\natural}(b)$, $w=\pi W$, and let $S_a(W,q')$
denote the scalar of \eqref{eq:horizontal} in the chosen frame at
$(w,\exp_{X^\vee}q')$. There are fixed positive radii $r_W,r_q$
such that on the closed polydisk $|b|_p\le r_W$, $|q'|_p\le r_q$
the Gauss norms satisfy, uniformly in the retained $T$,
\begin{equation}\label{eq:framebounds}
 \|h(w,\exp_{X^\vee}q')-1\|_{\rm G}<1,\qquad
 \|S_a(W,q')-1\|_{\rm G}<1.
\end{equation}
Indeed, first apply the invariant derivation estimate of
Lemma~\ref{lem:disk} to translation in $b$, including the inverted
chart generators. On a small fixed closed disk the translated
generators have bounded Gauss norms. Apply the same estimate in
the second variable over this normed algebra, including $h$, the
torus coordinate and both inverses. At $q'=0$ each equals $1$ by
rigidification and the choice of $h$. The coefficients
of positive total degree $j$ in $q'$ have norms at most $C^j$ for
a fixed $C$, by the degree and factorial bounds of that lemma.
Take $r_q$ within its common disk with $Cr_q<1$. This proves
\eqref{eq:framebounds} and bounds both reciprocals by the geometric
series.

Now replace $P^\natural$ by a sufficiently divisible fixed multiple
and multiply each $R_a$ in both directions by that integer.
The new extension classes are multiplied in the second direction.
The tuple $l$ scales by the integer and the $Y_a$ by its square by
functoriality of the two laws and the invariant differentials. This
preserves the desired independence. Choose the multiple so that
each $Q_a^\natural$ lies in the logarithm chart used in
\eqref{eq:change} and
\[
 Q_a=\exp_{X^\vee}(q_a),\qquad
 q_a=d\pi(\lambda_X^\natural\alpha_a^\natural l),\qquad
 |q_a|_p<r_q .
\]
Indeed, over our fixed local field choose a compact open subgroup
of the vector extension on which the logarithm is an isomorphism
onto a ball. Its projection is open in the compact abelian base.
Some multiple of each point therefore differs from a point of
this subgroup by a vector. Multiplication by successive powers of
$p$ sends both terms to zero. We use the
same multiple for the finite list. Here and below a morphism on the
logarithms denotes its differential.

Now fix the remaining complex approximation charts of
\cite[Lemma 19.4]{FW}, including the nonzero auxiliary determinant
used to express sections in affine generators. There is only one
generic variety. Clear the finitely many poles and zeros of the
required inverses into a fixed divisor. A second application of
Lemma~\ref{lem:avoid} leaves bounded values of all these generators
on the retained torsion rows. Translation of the first argument is
then defined in these charts on a uniform disk, by the same invariant
derivation estimate used above. We may decrease $r_W$ accordingly.
The extra generators are fixed at the actual $Q_a$, so this step
does not shrink the $q'$-disk in \eqref{eq:framebounds}.

Choose $n_0$ last. We require $[n_0]P^\natural=\exp(n_0l)$ and
$[n_0]_1R_a$ to lie in fixed logarithm charts at the identities
of their respective groups. The vector extension argument above
applies to $P^\natural$, and each $R_a$ is bounded. Thus we can
take $|n_0l|_p<r_W$ and all $n_0Y_a$ strictly inside a fixed closed
disk of convergence of the scalar exponential.

For fixed $q_a$ the horizontal lift $S(W,q_a)$ is continuous in $W$
and takes the identity to the identity of $G_{Q_a}$. Increase the
divisibility of $n_0$ so that each scalar
\[
             r_a=\frac{[n_0]_1R_a}{S([n_0]P^\natural,q_a)}
\]
lies in a disk about $1$ where the scalar logarithm is injective
with inverse the exponential. These choices use only finitely many
points over a fixed local field and precede all mesh levels.

\subsection*{Identifying the labels}
As $\alpha_a$ is self-adjoint, $\omega(l,\alpha_a l)=0$.
Write $g_a=Y_a+\omega(l,\alpha_a l)=Y_a$.
For $x=j_0/N$ the original point in \eqref{eq:original} corresponding
to \eqref{eq:central} has coordinates
\begin{equation}\label{eq:grid}
 \begin{aligned}
 W_1&=T+\exp_{X^\natural}(n_0 x l), & W_{\fr}&=T_{\fr},\\
 y_a&=\rho_a\exp(n_0 x g_a) S_a(W_1,q_a). &&
 \end{aligned}
\end{equation}
The intrinsic formula makes sense on every torsion label, since the
horizontal lift was constructed before chart deletion. At the
marking, \eqref{eq:change} gives
$\log_p r_a=n_0Y_a+\omega(n_0l,\alpha_a l)=n_0g_a$.
By the choice of disk, $r_a=\exp(n_0g_a)$ exactly. Thus before
reducing labels modulo $N$, the formula at $j_0=N$ with zero
torsion and $\rho_a=1$ gives $[n_0]\mathcal R_0$ with no residual
root of unity. Additivity now gives the division equation. The lifts fill the fiber because the vector
kernel has no $N$-torsion and the remaining kernel is $\mu_N^s$.
The horizontal section on torsion is a homomorphism. Changing the
chosen point above $j_0=1$ adds $j_0$ times one fixed torsion vector,
and the carry at $j_0=N$ is exactly the marking. Thus the relabeling
is linear modulo $N$ in the two Betti lattices. It may depend on the
place above $v_0$, but is independent of all frequencies.

\section{Polynomial approximation on a fixed variety}\label{sec:samples}

We verify the two shift estimates of Proposition~\ref{prop:tensor}.
For clarity, the analytic results used from \cite{FW} are the complex
character approximation and frequency localization of Lemmas 4.2
and 19.4, the block correction of Lemma 5.4, and the local matrix
approximation of Lemma 5.5. We explain the uniformity in the labels
and the changes at $v_0$.

\subsection*{Common bounds for a block of rows}
Fix a large constant $A>30$. At each $j_0$ and on either grid,
one can partition all but a fraction $O(R^{-A-2})$ of the labels
into blocks of cardinality between $R^{A+2}$ and $R^{O(1)}$.
At every place at most a fixed number of rows per block have
proximity to any of the polar divisors exceeding a bound $b_v$, with
\begin{equation}\label{eq:bv}
 \max_{v\mid\infty} b_v+\sum_{v\nmid\infty}w_v b_v+
 \max_{v\mid v_0} b_v\le R^{O(1)},\qquad
 w_v=[F_{N,v}:\Q_{v|_\Q}]/[F_N:\Q].
\end{equation}
Here we can use the same bounds at all $j_0$.

To see this, choose $L=\lceil R^{2A+5}\rceil$ independent uniform
shifts in the torsion kernel. Their projections to a given abelian
factor are independent uniform $N$-torsion points. We require every
$d_X+1$ projected translates of the fixed boundary divisor to have
empty intersection on that factor. The excluded tuples are contained
in a projective incidence image of dimension at most
$d_X+(d_X+1)(d_X-1)<d_X(d_X+1)$. The intersection count with
pullbacks by $[N]$ in Lemma~\ref{lem:avoid}, applied in characteristic
zero to the product, bounds the bad probability by
$O(L^{d_X+1}/N^2)$. Coincident shifts can also be excluded.

At an infinite place, the fraction on any translated torsion grid
where the norm of a defining section is $\le N^{-1}$ is
$O(N^{-\delta})$ for some $\delta>0$. In a finite analytic cover,
Weierstrass preparation bounds the volume of each sublevel set by
a positive power of the threshold. Enlarging it by mesh cells of
diameter $O(1/N)$ changes the threshold by at most a fixed multiple
of $1/N$. At a place above $v_0$ apply Lemma~\ref{lem:avoid} to
the projected translation, with its fixed threshold. At a specified
row and place the probability that at least $c$ of the shifts are
bad is at most
\[
                  (C L N^{-\min(\delta,1)})^c.
\]
There are only $N^{O(1)}$ rows and places under consideration by
\eqref{eq:fields}. Since $L=N^{o(1)}$, a fixed sufficiently large $c$
makes the union bound tend to zero.

For the other places use that the $d_X+1$ translated divisors
have empty intersection. In fixed projective coordinates take a
finite list of multihomogeneous equations for the incidence condition
$w+t_j$ on the divisor, including the equations of the base.
For each selected tuple of shifts the equations in $w$ have no
common projective zero. A power of each coordinate lies in their
ideal. The power can be chosen uniformly, since surjectivity of
the homogeneous multiplication matrices in a given degree is open
and the increasing opens cover a quasi-compact parameter locus.
Solving on a maximal minor gives certificates of bounded joint
height for each tuple, since the inputs have fixed degrees and the
shifts have bounded projective heights. Evaluate the identities at
a maximal coordinate of $w$. The minimum of the proximities in the
tuple is bounded by the local sizes of the certificates and the
normalized coordinates of the shifts, up to constants from the
fixed metrics. These constants vanish at almost all places.
Summing over the $O(L^{d_X+1})$ tuples gives \eqref{eq:bv}.
This is the projective argument of \cite[Lemma 19.2]{FW}.

As long as an $R^{-A-2}$ fraction is unused, averaging gives a
translate of the chosen shifts containing at least $LR^{-A-2}$
unused rows. Make these rows one block and repeat. The bounds hold
for all such translates, which proves the partition assertion.

\subsection*{Correction and original shifts}
For $Q=m$ or $P_{\scal}$ consider diagonal arrays of jet multipliers
given by polynomials in the fixed chart generators and $x$, with
degree and joint logarithmic coefficient size $QR^{O(1)}$, including
separate local bounds above $v_0$. Coefficients of formal parameters
are taken together. Arbitrary specified rows may be set to zero.
There is one right factor $C_0'$ over $F_N$, independent of the
parameters, with rank fraction of $I-C_0'$ bounded by $O(R^{-A})$,
such that the corrected arrays have joint size $QR^{O(1)}$ and this
same local log bound at every $v\mid v_0$.

Here are the details of the application of
\cite[Lemmas 5.4 and 19.3]{FW}. The abelian projections of the
division points have bounded ample heights by the quadratic law
for canonical heights. In bounded frames on a finite affine cover
the vector addition discrepancies and the logarithms of the
multiplicative discrepancies and their inverses are bounded by
fixed local constants, zero outside a fixed set at finite places.
Compare the $N$-fold sum with the fixed marking multiplied by $j_0$.
In vector coordinates the accumulated error is $O(N)$ at infinity
and bounded by the largest local error at finite places before
division by $N$. In the multiplicative coordinates take logarithms
of absolute values before dividing by $N$. Changing frames to
the chosen affine chart adds at most a fixed multiple of the polar
proximity to these logarithmic bounds, by clearing the fixed poles.
The weighted sum for a single row is bounded using its ample height
and the denominator of $j_0/N$. Thus the simultaneous row height
is $QR^{O(1)}$, and \eqref{eq:bv} bounds all nonexceptional rows
at a place with common thresholds.

On a block of length $l_0$ with at most $c$ exceptional rows, the
block correction is $(I-UV)\otimes I_{\rm jet}$ where
$U_{ih}=i^h$ for $0\le h<c$. At each place the exceptional rows of
$UV_v$ are prescribed to be the corresponding identity rows by
Lagrange interpolation. Lemma 5.4 of \cite{FW} simultaneously
approximates the $V_v$ by a single $V$ over $F_N$. Its size bound
for the corrected array is
\[
 O_c\bigl(l_0(H_2+\log(2l_0))+\log([F_N:\Q]\operatorname{rd}(F_N))\bigr),
\]
where $H_2$ bounds the individual row heights and the joint local
thresholds, and $\operatorname{rd}$ denotes root discriminant.
Use the maximum over all coefficients in each row. The exceptional
sets do not depend on a monomial, and the sum of the heights of
the rows bounds the height of the block maximum. The same block
length bound and denominator in that lemma work for all blocks,
including its local bound at $2$. Taking the zero factor on discarded
blocks gives the claimed rank fraction since $c/l_0=O(R^{-A-2})$.
In particular one never sums a rank bound over the parameter
monomials.

Fix the desired exponent in the distinguished complex approximation
once for the construction in \cite[Proposition 3.4(1)]{FW}.
For each $r$, the complex approximation in \cite[Lemma 19.4]{FW}
gives an algebraic polynomial $f_r$ in the original generators and
$x$, of degree and joint logarithmic coefficient size
$D_f=mR^{O(1)}$, with this logarithmic bound also above $v_0$.
On rows outside the complex polar tubes its multiplication jets agree
with the character jets at the distinguished embedding up to norm
$2^{-mR^c}$ for any prescribed fixed $c$ after choosing the degree
constant. Only the fixed complex uniformization, algebraic frames
and the fixed affine generators enter this estimate. Their existence
over the generic fiber was checked in Section~\ref{sec:avoid}.
Passing to jets adds $O(J_0)$ to the degree and
$O(J_0\log(2+D_f+J_0))$ to the log size by invariant
differentiation and the common factorial $J_0!$.
Apply the common correction to these original jets, with poles set
to zero, to get $L_r$.

For any complex comparison, first take the complete analytic
multiplier on the complement of the complex tubes, zero inside.
On the common retained rows the difference from the corrected array
factors through $I-C_0'$. Other rows contribute at most their
fraction to the rank. The log norm of the difference is bounded
by subtraction of the two bounded arrays. Thus only the complex
tubes and the cube boundary need enlargement in the localization
lemma. The same argument at an embedding over the chosen embedding
of $F_1$ applies after the linear permutation of the division points.

The degree, rounding precision, block partition and right correction
used to define $L_r$ depend on $m$ and fixed exponents alone.
For any admissible sequence the complete multiplier on the retained
complex region has log norm $mR^{O(1)}\le P_{\scal}R^{O(1)}$.
In \cite[Lemma 4.2]{FW} the Fourier cutoff and boxes may therefore
be chosen at each trial precision without changing $L_r$. This proves
the first estimate of Proposition~\ref{prop:tensor}.

\subsection*{The polynomial at the receiving place}
Fix any admissible sequence. In particular the following construction
can be made on the sequence selected in Proposition~\ref{prop:tensor}.
Take formal parameters $\Lambda_0=(l,(g_a)_a)$ with true value
$\Lambda_p$. At $v\mid v_0$ keep the bounded comparison rows of
Section~\ref{sec:avoid} and precisely their original partners. In
$f_r$ first substitute
\begin{equation}\label{eq:first}
 \begin{aligned}
 W_1&=V_1+\exp_{X^\natural}(x'u),&
 W_{\fr}&=V_{\fr},\\
 y_a&=Z_a^* \exp(x'u_a')S_a(W_1,q_a'),&
 x&\longmapsto x'.
 \end{aligned}
\end{equation}
Use the corresponding reciprocals for the inverse coordinates.
Expand the whole expression through total degree
$A_1=\lceil C_1P_{\scal}\rceil$ in the independent small variables
$u,(u'_a),(q_a')$. Only then set
\[
      u=n_0l,\qquad u'_a=n_0g_a,\qquad
      q_a'=d\pi(\lambda_X^\natural\alpha_a^\natural l).
\]
Both grids use $X$ itself, so transport of this polynomial between
the two abelian varieties is the identity.

For the final jet in $(\xi_0,v',Z',S')$ make the substitutions
\begin{equation}\label{eq:final}
 \begin{aligned}
  x'&=x+\xi_0,& V_1&=T+\exp_{X^\natural}(v'-n_0l\xi_0),\\
  V_{\fr}&=T_{\fr}+\exp_{X^\natural}(S'),&
  Z_a^*&=\rho_a\exp\bigl(Z'_a+\omega(v',\alpha_a l)-n_0g_a\xi_0\bigr).
 \end{aligned}
\end{equation}
The exponential on the columns acts separately. Truncate in the jet
variables in degrees $<J_0$, retaining every parameter contribution
to these coefficients. Let $D_v(\Lambda_0)$ denote multiplication
by these jets in the original ordering, with zeros on omitted rows.
It has coefficients over $F_N$, since before evaluation we used
only algebraic derivations, torsion points and rational scalars.

\subsection*{The jet at a translated torsion point}
At the true parameters the terms in $\xi_0$ cancel in the group
coordinates of \eqref{eq:first}. The first argument becomes
$W_0+\exp_{X^\natural}(v')$, where $W_0=T+\exp_{X^\natural}(n_0xl)$,
and the scalar exponent becomes $n_0xg_a+Z'_a+\omega(v',\alpha_a l)$.
To compare with the algebraic jet we apply the local formula
\eqref{eq:change} only to the increment, since $W_0$ may lie outside
the identity chart.

Fix $a$. Write $R_{a,0}$ for the component in $G_{Q_a}$ of the row
\eqref{eq:grid} and $R_{a,\xi}=R_{a,0}+_1\delta R_a$ for its
translate in the algebraic jet. By the tangent coordinates of
Section~\ref{sec:criterion}, the small increment satisfies
\[
 d\pi(\log\delta R_a)=d\pi(v'),\qquad
 \theta_{Q_a^\natural}(\log\delta R_a)=Z'_a .
\]
Additivity of \eqref{eq:horizontal} in the first argument on the
common disks of Lemma~\ref{lem:disk} gives an identity of scalars
\[
 \frac{R_{a,\xi}/S(W_0+\exp_{X^\natural}(v'),q_a)}
      {R_{a,0}/S(W_0,q_a)}
       =\frac{\delta R_a}{S(\exp_{X^\natural}(v'),q_a)} .
\]
The right side equals $1$ at the origin of the jet and is independent
of the row. Shrink the jet disk uniformly so that this scalar lies
where the logarithm and exponential are inverse. Its logarithm is
$Z'_a+\omega(v',\alpha_a l)$ by \eqref{eq:change}, since
$\log Q_a^\natural=\lambda_X^\natural\alpha_a^\natural l$.
Exponentiating there and using
$R_{a,0}/S(W_0,q_a)=\rho_a\exp(n_0xg_a)$ proves the claimed identity
of analytic functions and hence of all jet coefficients. In particular
the term $\omega(v',\alpha_a l)$ survives even though
$\omega(l,\alpha_a l)=0$. Denote the exact uncorrected multiplier
on these rows, with the same zeros, by $D_{v,*}$.

\subsection*{Uniform truncation at the receiving place}
Let $t=(u,(u'_a),(q'_a))$ be the independent variables in
\eqref{eq:first}, with true values $t_p$. Use the closed disks of
Section~\ref{sec:avoid} with coordinate radii $\varrho_i$ for $t_i$.
Fix $0<\vartheta<1$ with $|(t_p)_i|_p\le\vartheta \varrho_i$ for all $i$.
For this estimate keep $t$ free and use the true values of $l,g_a$
in \eqref{eq:final}. On a sufficiently small fixed jet disk we have
$|x'|_p\le1$ since $p\nmid N$, and
\[
          |v'-n_0l\xi_0+x'u|_p\le r_W .
\]
We can keep $S'$ and $Z'_a+\omega(v',\alpha_a l)-n_0g_a\xi_0$
inside their respective disks by shrinking the jet disk alone. Thus
\eqref{eq:framebounds} applies throughout the product of the two
polydisks. The scalar exponentials and their inverses have Gauss
norm one, as do the torsion scalars $\rho_a$. All generators in
$f_r$, including the reciprocals in \eqref{eq:first}, consequently
have uniformly bounded Gauss norms.

The degree and coefficient bounds for $f_r$ give a Gauss norm at
most $2^{O(D_f+1)}$ for the full substitution. The coefficient of
$t^\nu$, viewed as a function of the jet variables, has norm at most
$2^{O(D_f+1)}\prod_i \varrho_i^{-\nu_i}$. At $t_p$ its contribution is
therefore bounded by $2^{O(D_f+1)}\vartheta^{|\nu|}$. Taking the
maximum over $|\nu|>A_1$ bounds the tail by the ultrametric inequality.
Extraction of coefficients of jet degree $<J_0$ on the fixed jet
disk costs a factor $2^{O(J_0)}$. With $c_1=-\log_2\vartheta>0$
we obtain
\[
 \|D_v(\Lambda_p)-D_{v,*}\|_v
        \le 2^{-c_1A_1+O(D_f+J_0+1)}\le 2^{-40P_{\scal}}.
\]
Indeed $c_1$ is independent of the mesh and the place above $v_0$.
Since $D_f+J_0+1=mR^{O(1)}=o(P_{\scal})$ along every admissible sequence,
one fixed $C_1$ with $c_1C_1>41$ suffices eventually. The correction
and local lift below are made at this same $P_{\scal}$.

For the coefficient bounds, an invariant differentiation adds bounded
degree and multiplies the archimedean coefficient sum by at most a
fixed multiple of the current degree plus one. It uses a fixed
denominator. Products of divided powers of total degree $j$ use a
denominator dividing $j!$ up to a fixed constant to a linear power.
For the section in \eqref{eq:horizontal} use the same calculation
on the invariant fields evaluated at the rigidification. The last jet
costs another $J_0!$ and at most $2J_0$ extra parameter degree.
A common power of $N$ clears the $x$-denominators. With
$D_1=A_1+D_f+J_0+1$, the total degree is $O(D_1)$ and the extra
logarithmic cost is $O(D_1\log(2+D_1+N))$. This is
$P_{\scal}R^{O(1)}$.

\subsection*{One lift of a small-rank discrepancy}
Apply the common right correction to the coefficient arrays on the
comparison grid and return to the original ordering. Call the factor
$C_v$. Define
\[
        E_v=(L_r-D_{v,*})+D_v(\Lambda_p)(I-C_v).
\]
The first summand costs the original correction and the deletion of
$O(1/N)$ of the rows. The second costs at most the rank of $I-C_v$.
The local log norm of $D_{v,*}$ is $mR^{O(1)}$ by boundedness of
the retained charts. The approximation just proved controls
$D_v(\Lambda_p)$, and the corrected coefficient bound controls
$D_v(\Lambda_p)C_v$. Subtraction gives log norm
$P_{\scal}R^{O(1)}$ for $E_v$.

By \cite[Lemma 5.5]{FW} lift $E_v$ once to a matrix $\widehat E_v$
over $F_N$ of no larger rank, precision $2^{-40P_{\scal}}$, and
joint size $P_{\scal}R^{O(1)}$. The bound in that lemma adds only
the precision in bits and logarithms of the rank, field degree
and root discriminant to the given local bound. The common power
of $p$ clearing the denominators can be chosen uniformly. Put
\[
             L_{r,v}(\Lambda_0)=D_v(\Lambda_0)C_v+\widehat E_v .
\]
The exact identity
\[
 L_r-L_{r,v}(\Lambda_p)
     =D_{v,*}-D_v(\Lambda_p)+E_v-\widehat E_v
\]
proves the required accuracy without multiplying a truncation error
by a possibly large correction.

\subsection*{Complex samples and their frames}
Define the triangular polynomial change of coordinates
\begin{equation}\label{eq:frame}
 K_{\Lambda_0}(x,v,Z,S)=
  \bigl(x,\ v-n_0lx,\ (Z_a+\omega(v,\alpha_a l)-n_0g_ax)_a,\ S\bigr).
\end{equation}
It has polynomial inverse, obtained by first recovering $v$ and then
$Z$. At an embedding $\sigma$ let $\Omega_\sigma$ be the period
matrix for $(X^\sigma)^\natural$ in the algebraic symplectic frame
and a symplectic Betti basis. Put
\begin{equation}\label{eq:Ds}
 \begin{aligned}
 C_\sigma&=\tau\Omega_\sigma^{-1},
 &D_\sigma(x,v,Z,S)&=(\tau x,C_\sigma v,Z,C_\sigma S),\\
 \tau M_{\sigma,j}^{-1}&=D_\sigma\sigma(K_j).
 \end{aligned}
\end{equation}
The last equality follows directly from \eqref{eq:final}. A torus
logarithm is divided by $\tau$ to become a period coordinate,
an abelian logarithm is multiplied by $\Omega_\sigma^{-1}$, and
the additive coordinate is unchanged. The norms of $M_{\sigma,j}$
and its inverse are polynomial in $m$ for all integer nodes of
polynomial size, by triangularity. Substitution of such nodes costs
$O(D_1\log m)$ bits.

Under $\sigma$, use the same Betti basis on all copies of $X^\sigma$
and the usual period of the scalar torus. The permutation from
\eqref{eq:grid} followed by this comparison is linear modulo $N$.
The polynomial of \eqref{eq:first}, after its total truncation, is
a polynomial in the comparison chart generators and the scalar
torus variables. Its jet in the increment $M_{\sigma,j}^{-1}\xi$
is exactly \eqref{eq:final} at the node. Thus the complex localization
estimate of \cite[Lemmas 4.2 and 19.4]{FW} applies. More explicitly,
outside the fixed polar tubes of width $R^{-b}$ the generators have
norm $R^{O(1)}$ on smaller complex neighborhoods. Hence the log
norm bound there is $P_{\scal}R^{O(1)}$. The sublevel estimate used
above permits the enlarged tubes and boundary strips to have
fraction $O(R^{-A})$ on choosing $b$ large. Use the complete analytic
multiplier on this good region, even on rows deleted at $v$.
Only after localization subtract the deleted rows, the right
correction and the constant lift. Their combined rank fraction is
$O(R^{-A})$, and subtracting the two bounded complete matrices
bounds the log norm of their difference. This proves the second
estimate of Proposition~\ref{prop:tensor}.

\section{The dimension contradiction}\label{sec:cone}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
Connected Mumford--Tate equality for this very $X$ is the input
\cite[Theorem 1.1]{MT}. We have verified the two approximation
estimates for Proposition~\ref{prop:tensor}. We finish by constructing
the forbidden tensor from a hypothetical polynomial relation.

Choose a finite list of rational Hodge endomorphisms $t_i$ of
$H^{\otimes a_i}$ cutting out $\mathcal G$ in $\GL(H)$. The
description by invariant tensors permits equal numbers of $H$ and
$H^\vee$ factors, because the group contains the weight scalars.
Such tensors are endomorphisms of tensor powers. Noetherianity
reduces the list to a finite one. Their de Rham realizations
$t_{i,\dR}$ are algebraic and their conjugate Betti realizations are
rational by absoluteness of Hodge cycles for abelian varieties
\cite{Del}. Let $\cY$ be the reduced closure in $\Mat_n$ of the
invertible solutions of
\[
              S^{\otimes a_i}t_{i,\dR}=t_{i,\dR}S^{\otimes a_i}
                         \qquad\text{for all }i.
\]
Taking the closure from the invertible locus avoids extra components
supported on singular matrices. The identity is a solution, and
comparison identifies the invertible locus over $\C$ with a conjugate
of $\mathcal G$. The latter is connected. Thus $\cY$ is an irreducible
cone of dimension $h$, and
\[
      \cX=\Aff^{1+a_*}_{x,v,Z}\times\cY_S,\qquad
                \delta_X=\dim\cX=1+a_*+h .
\]
For any cone $Z'$ let $L_k(Z')$ denote the span of the $k$-fold
tensor powers of its points. A homogeneous polynomial vanishes on
the cone exactly when its corresponding linear form annihilates
this span. Thus $\dim L_k(Z')$ is its degree-$k$ Hilbert function.
For $\cX$, separating degree $j$ in $S$ and degree $k-j$ in the
free variables gives exactly \eqref{eq:Dk}. In particular
\begin{equation}\label{eq:hilbert}
             \dim L_k(\cX)=D_k\asymp k^{\delta_X-1}.
\end{equation}

The transformed cone $D_\sigma\sigma(\cX)$ is defined over $\Qb$.
Indeed the equations for the new matrix have source tensors
$\sigma(t_{i,\dR})$ and target tensors obtained by conjugating these
by $C_\sigma^{\otimes a_i}$. The powers of $\tau$ cancel in
conjugation, leaving the rational Betti tensors. This also describes
the closure over $\Qb$.

Use a symplectic basis $e_1,\ldots,e_n$ with matrix
$J_\omega$ for $\omega$ and put
$\mu(S)=\omega(Se_{d_X+1},Se_1)$, so $\mu(I_n)=1$.
The polarization comparison
$\Omega_\sigma^{\mathsf t}J_\omega\Omega_\sigma=\tau J_\omega$
is the Chern class pairing on period loops. In particular
$C_\sigma^{\mathsf t}J_\omega C_\sigma=\tau J_\omega$ and
$\mu(C_\sigma S)=\tau\mu(S)$.
On $x\det(S)\mu(S)\ne0$ use the last two components of the
recovery map in \cite[(18.1)]{FW}. Here the comparison variety is
$X$ itself and there is no unit-root projection to recover. The
resulting rational map is homogeneous of degree zero.
\begin{equation}\label{eq:recover}
     \Phi(x,v,Z,S)=
       \left(-\frac{S^{-1}v}{n_0},-\frac{xZ}{n_0\mu(S)}\right).
\end{equation}
It is dominant, since $x=1,\ S=I_n$ already give every value.
It has the same formula after the comparison \eqref{eq:Ds},
as the $C_\sigma$ in the first quotient and the $\tau$ in the
second cancel. Finally
\[
         u_p=K_{\Lambda_p}e=(1,-n_0l,-n_0(g_a)_a,I_n),
           \qquad \Phi(u_p)=(l,(Y_a)_a).
\]

Suppose $f\ne0$ over $\Qb$ vanishes at this tuple. Take the reduced
closure $\cZ$ in $\cX$ of $f\circ\Phi=0$ on the displayed open.
It is a proper cone by dominance, contains $u_p$ after base change,
and has dimension at most $\delta_X-1$. Each
$D_\sigma\sigma(\cZ)$ is algebraic over $\Qb$ by the comparison
of the ambient cone and the invariance of \eqref{eq:recover}.
Use all embeddings of a fixed field defining the original data
and $f$, with fixed Betti markings, and take the union of the
transformed cones and all their algebraic conjugates. This is a
finite union $\mathcal Z_{\Q}$ defined over $\Q$, independent of
$k$. By the Hilbert polynomial and \eqref{eq:hilbert}, for all
large fixed $k$,
\[
        0<\dim L_k(\mathcal Z_{\Q})
                =O(k^{\delta_X-2})<D_k.
\]
Positivity follows since $\cZ$ meets the open with $x\ne0$.
Enlarging the field for a linear projector below need not change
the union, since the markings can be retained over each earlier
embedding.

Fix such a $k$. Choose a linear projector $P_0$ over a number field
onto $L_k(\cZ)$, enlarging $F_1$ before the level selection.
We use the projector construction of \cite[(17.5)]{FW}. Since
$K_{\Lambda_0}$ is triangular with identity diagonal blocks, its
inverse is polynomial and no determinant factor is needed. Put
\begin{equation}\label{eq:projector}
 H_*(\Lambda_0)=
 (K_{\Lambda_0}^{-1})^{\otimes k}
            P_0\bigl((K_{\Lambda_0}e)^{\otimes k}\bigr).
\end{equation}
This is polynomial by \eqref{eq:frame}. At the true parameters
$P_0$ fixes $u_p^{\otimes k}$, so $H_*(\Lambda_p)=e^{\otimes k}$.
At any integer node $j$ the identity \eqref{eq:Ds} cancels the
outer inverse frame in \eqref{eq:projector}. It follows that
\[
  (\tau M_{\sigma,j}^{-1})^{\otimes k}\sigma(H_*(j))
     \in L_k(D_\sigma\sigma(\cZ))_{\C}
     \subseteq L_k(\mathcal Z_{\Q})_{\C}.
\]
The last space is the complexification of a fixed rational space
of dimension strictly between zero and $D_k$. This contradicts
Proposition~\ref{prop:tensor} and proves the mixed logarithm theorem.
\end{proof}

Theorem~\ref{thm:mixed} supplies Lemma~\ref{lem:parameters} and
therefore Proposition~\ref{prop:lower}. Together with the upper
bound proved in Section~\ref{sec:upper}, this completes the proof
of Theorem~\ref{thm:main}. The argument gives no effective value of
the final layer $m_0$.

\section*{AI disclosure}
GPT-6.3 Astra produced the result and the manuscript. The proof has not
been formally verified and should be treated as unverified.
\end{document}